\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[english]{babel}
\usepackage{array,tabularx,ragged2e}
\usepackage{mathtools}
\usepackage{caption}
\usepackage{xurl}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,matrix,decorations.pathreplacing,decorations.markings,patterns}
\newcolumntype{L}[1]{>{\RaggedRight\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\RaggedRight\arraybackslash}X}
\AtBeginDocument{\lefthyphenmin=3\righthyphenmin=3}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Cross Product Has a Sporadic Cousin: From Three Dimensions to the O'Nan Algebra},pdfauthor={Syrinx Achatini}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem*{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{conjecture}{Conjecture}
\newtheorem{question}[conjecture]{Question}
\newcommand{\ON}{\mathrm{O'N}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\M}{\mathcal M}
\newcommand{\Rop}{\mathcal R}
\newcommand{\F}{\mathbb F}
\newcommand{\sg}{\sigma_g}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\transpose}{\mathsf T}
\tikzset{plate/.style={draw=black,text=black,line width=.45pt,font=\small,>=Stealth},
  solidpoint/.style={circle,fill=black,inner sep=0pt,minimum size=4pt},
  openpoint/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=4.6pt}}
\title{The Cross Product Has a Sporadic Cousin: From Three Dimensions to the O'Nan Algebra}
\author{Syrinx Achatini}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Passing from the vertices of a projective triangle to its sides and back gives the identity
$\operatorname{adj}(\operatorname{adj} A)=(\det A)A$ for $3\times3$ matrices of homogeneous coordinates.
Its linearization at the identity is $\Phi^2(X)=X+\tr(X)I$, where $\Phi$ can be expressed in terms of cross products on vectors and covectors.

Over a finite field of odd order we classify pairs of alternating trilinear forms on a space of dimension at least three and its dual.
We require the associated products to satisfy this linearized identity and the conjugations by their common stabilizer to span the commutant of $\Phi$.
Besides the three-dimensional cross product we find just one family, in dimension $45$ over $\F_{7^f}$.
Its stabilizer is $3.\ON$, inducing the O'Nan simple group on the matrix space.
The two products combine to give a simple algebra of dimension $90$.
The fixed subalgebra of a subgroup of order eight recovers the three-dimensional cross product.
The proof uses the classification of finite simple groups and character calculations.
\end{abstract}

\section{Introduction}\label{sec:1}

Join the three vertices of a triangle in the projective plane to obtain its sides.
Intersect the sides in pairs and we are back at the three vertices.
In homogeneous coordinates both constructions are cross products.

What has happened to the three vectors representing the vertices?
Each has been multiplied by the same number.
Over the reals this number is the signed volume of the parallelepiped spanned by the original vectors.

\subsection{Cofactors of cofactors}\label{sec:1.1}

Write the coordinates of the vertices as the columns of an invertible matrix $A=[\,a\ b\ c\,]$.
The line through $b$ and $c$ has equation $\det(b,c,z)=0$, so its coordinates form the covector
\[
 b\times c=\det(b,c,-).
\]
Dually, two lines $\beta,\gamma$ meet at the point represented by $\beta\star\gamma$.
More precisely, $\delta(\beta\star\gamma)=\det^\vee(\beta,\gamma,\delta)$, where $\det^\vee$ is the determinant in the dual basis.
Thus $\times$ and $\star$ have the same multiplication table in dual bases.

Write the coordinates of the sides as rows, in order of the vertices opposite them.
We obtain the adjugate of $A$, the transpose of its cofactor matrix.
Each row takes the value $\det A$ on the opposite vertex and vanishes on the other two.
Thus
\[
 A^\#=\begin{pmatrix} b\times c\\ c\times a\\ a\times b \end{pmatrix},
 \qquad A^\# A=(\det A)I .
\]
Taking cross products of the rows and writing the intersections as columns gives the adjugate of $A^\#$.
Since $A^\#=(\det A)A^{-1}$, we have $\det(A^\#)=(\det A)^2$ and hence
\[
 (A^\#)^\#=(\det A)^2(A^\#)^{-1}=(\det A)A .
 \tag{1}\label{eq:1}
\]
The first column alone gives the vector identity
\[
 (c\times a)\star(a\times b)=(\det A)a .
\]

Now let the vertices move. The change on the right comes partly from the motion of the vertex and partly from the change in volume.
Start with the coordinate triangle and write $A=I+tX$, so that the three columns of $X$ give the displacements of the vertices.
Work modulo $t^2$ to retain just the initial values and their first variations.
If $\Phi(X)$ gives the corresponding displacements of the sides, then
\[
 (I+tX)^\#=I+t\Phi(X),\qquad
 \det(I+tX)=1+t\tr X .
\]
Comparing coefficients in $A^\# A=(\det A)I$ gives
\[
 \Phi(X)=\tr(X)I-X .
 \tag{2}\label{eq:2}
\]
To recover the vertices from the sides we use the same adjugate formula.
Consequently \eqref{eq:1} gives
\[
 I+t\Phi\bigl(\Phi(X)\bigr)
   =\bigl(1+t\tr X\bigr)(I+tX).
\]
The coefficients of $t$ yield
\[
 \boxed{\ \Phi^2(X)=X+\tr(X)I.\ }
 \tag{3}\label{eq:3}
\]
The trace term comes from the determinant in \eqref{eq:1}.
It scales all three vectors alike and is invisible in the projective plane.

\subsection{Four cross products}\label{sec:1.2}

In three dimensions two independent vectors span a hyperplane.
In dimension $n$ it takes $n-1$ vectors to do so.
How can we express \eqref{eq:3} in arbitrary dimension while keeping both products binary?

Consider a rank-one displacement $X=x\otimes\alpha$, acting by $Xz=\alpha(z)x$.
Its trace is $\alpha(x)$.
By \eqref{eq:2} and the vector triple product identity,
\[
 \Phi(x\otimes\alpha)z
 =\alpha(x)z-\alpha(z)x
 =(x\times z)\star\alpha .
\]
The last expression has a geometric interpretation.
Join $x$ to $z$ and intersect the resulting line with $\alpha$.
The first product takes two vectors to a covector. The second takes two covectors to a vector.

Let $k=\F_q$, where $q=p^f$ is odd, and let $V=k^n$ with $n\ge3$.
Consider two bilinear products
\[
 \begin{aligned}
 V\times V &\longrightarrow V^\vee,& (x,y)&\longmapsto x\times y,\\
 V^\vee\times V^\vee &\longrightarrow V,&
 (\alpha,\beta)&\longmapsto\alpha\star\beta .
 \end{aligned}
\]
The line joining two points contains both, and the intersection of two lines lies on both.
The algebraic content of these incidences is that each product pairs to zero with either input.
Equivalently, we require alternation of the two trilinear forms
\[
 T(x,y,z)=(x\times y)(z),\qquad
 S(\alpha,\beta,\gamma)=\gamma(\alpha\star\beta).
\]
Indeed, each form vanishes when the last argument agrees with either of the first two, giving alternation by polarization.

On $\M=\End_k(V)$ define
\[
 \Phi(x\otimes\alpha)z=(x\times z)\star\alpha .
 \tag{4}\label{eq:4}
\]
Bilinearity in $x,\alpha$ determines a unique linear operator on $\M$.
Take a basis $e_i$ with dual basis $e^i$.
Expanding $\Phi(x\otimes\alpha)$ by columns and applying \eqref{eq:4} again, we can write \eqref{eq:3} as
\[
 \sum_i \Bigl(\bigl((x\times e_i)\star\alpha\bigr)\times z\Bigr)\star e^i
 =\alpha(z)x+\alpha(x)z .
\]
The four products on the left alternate between the two tables, and the sum is independent of the basis.
Since the rank-one matrices span $\M$, this identity is equivalent to \eqref{eq:3}.

By \eqref{eq:3}, $\Phi$ commutes with $X\mapsto\tr(X)I$ and therefore preserves the traceless matrices.
On this space $\Phi^2=\id$, so in odd characteristic it splits into the directions that $\Phi$ fixes and those that it negates.
The ordinary cross product negates every traceless matrix.
In our $45$-dimensional example both spaces occur, with dimensions $406$ and $1618$.

The vector cross products of Brown and Gray~\cite{BG} are defined on a space with a nondegenerate symmetric bilinear form.
They require orthogonality to the inputs and prescribe the squared length of the product.
In their classification the nontrivial binary cross products occur in dimensions three and seven.
Here we use the natural pairing of a space with its dual and impose the fourfold identity above.

\subsection{Change of basis}\label{sec:1.3}

In dimension three every change of basis of determinant one preserves both cross products.
The conjugation it induces on matrices therefore commutes with $\Phi$.
Conversely, every linear operator commuting with $\Phi$ is a linear combination of these conjugations.
We prove this in Section~\ref{sec:2} using matrix units.

For a general pair of products, write $g'=g^{-\transpose}$ for the action of $g\in\GL(V)$ on the dual.
Their common stabilizer $G$ consists of the $g$ satisfying
\[
 \begin{aligned}
 (gx)\times(gy)&=g'(x\times y),\\
 (g'\alpha)\star(g'\beta)&=g(\alpha\star\beta).
 \end{aligned}
\]
Put $\sg(X)=gXg^{-1}$ and $\Gamma=\{\sg:g\in G\}$.
Since $\sg(x\otimes\alpha)=gx\otimes g'\alpha$, each $\sg$ commutes with $\Phi$.

\medskip
\noindent\textbf{Question.} Which pairs of products satisfy both identities
\[
 \begin{gathered}
 \Phi^2(X)=X+\tr(X)I\qquad(X\in\M),\\
 \{A\in\End_k(\M):A\Phi=\Phi A\}
       =\operatorname{span}_k\Gamma\;?
 \end{gathered}
 \tag{5}\label{eq:5}
\]

\subsection{Where does forty-five come from?}\label{sec:1.4}

In 1976 O'Nan gave evidence for the existence of a new simple group~\cite{O}.
A link with the cross product emerges from the trilinear forms over $\F_7$.
The entry for $\ON$ in the \emph{Atlas of Finite Groups}~\cite{ATLAS} lists two $45$-dimensional representations of the triple cover and the associated alternating trilinear forms.

There is a simple source for the number $45$.
Let the Mathieu group $M_{11}$ permute eleven coordinates and take the ten-dimensional subspace of coordinate sum zero.
Its exterior square has dimension $\binom{10}{2}=45$.
On this exterior square Ryba~\cite[\S\S2--3 and 7]{R} found a four-dimensional space of $M_{11}$-invariant alternating trilinear forms.
He chose one of them and proved that its full stabilizer over $\F_7$ is the triple cover $3.\ON$.
In the same paper~\cite[\S8]{R} he put two dual $45$-dimensional representations together to obtain an action of $3.\ON{:}2$ in dimension $90$.
See also Ivanov~\cite[\S10.3]{I} for the history of the constructions of the group.

Another clue comes from modular characters.
Henke, Hiss and M\"uller~\cite[\S2.1]{HHM} computed the $7$-modular decomposition matrices of the triple cover.
Tensoring the $45$-dimensional module with its dual gives three composition factors of dimensions
\[
 45^2=1+406+1618.
\]
This tensor product is precisely our matrix space.
In Section~\ref{sec:3} we start with the forms and explain why $406$ and $1618$ are the two eigenvalue multiplicities on the traceless matrices.
Our classification also goes in the other direction.
Above dimension three, \eqref{eq:5} determines the dimension, the characteristic and the simple group acting by conjugation.

\begin{theorem}\label{thm:classification}
Let $k=\F_q$ have odd order and let $n\ge3$.
Up to a change of basis in $V$ and the corresponding dual change in $V^\vee$, the solutions of \eqref{eq:5} are precisely the following.
Here $\varepsilon=\pm1$ and the forms $T_0,S_0$ are given in Section~\ref{sec:3}.
\begin{center}
\normalfont
\setlength{\tabcolsep}{1.35em}
\begin{tabular}{ccccc}
\toprule
$n$ & Field & $(T,S)$ & $G$ & $\Gamma$\\
\midrule
$3$ & All such $k$ & $(\det,\varepsilon\det^\vee)$ & $\SL_3(q)$ & $\PSL_3(q)$\\
$45$ & $\F_{7^f}$, $f\ge1$ & $(aT_0,\varepsilon a^{-1}S_0)$ & $3.\ON$ & $\ON$\\
\bottomrule
\end{tabular}
\end{center}
The form $\det^\vee$ is dual to the volume form $\det$, and $3.\ON$ denotes the triple central cover of the O'Nan group.
In the second row $a$ runs through representatives of $k^\times/(k^\times)^3$.
There are two equivalence classes in the first row and six in the second.
\end{theorem}

In dimension three the group varies with $q$.
In dimension $45$ both standard forms are defined over $\F_7$ and their stabilizer remains the same finite group over every finite extension.

Sections~\ref{sec:2} and~\ref{sec:3} verify \eqref{eq:5} for the determinant and for Ryba's forms.
For the converse we start with the traceless matrices.
Section~\ref{sec:4} shows that for $n>3$, after we factor out the scalars among them, the two eigenspaces of $\Phi$ are irreducible under conjugation.
In Section~\ref{sec:5} we use this restriction and the classification of finite simple groups to identify the O'Nan group and recover the products from it.
In Section~\ref{sec:6} we combine the products into a $90$-dimensional algebra and determine its automorphism group.

\smallskip
\noindent\emph{Use of AI.} GPT~6.3 Astra was used to draft and proofread the manuscript and write the code.

\section{The choices in dimension three}\label{sec:2}

Choose volume forms $\det,\det^\vee$ taking the value one on a chosen pair of dual bases.
Both $\Lambda^3 V^\vee$ and $\Lambda^3 V$ are one-dimensional, so every pair has the form $a\det,b\det^\vee$.
The products in \eqref{eq:4} contribute factors of $a$ and $b$ respectively.
By \eqref{eq:2},
\[
 \Phi(X)=ab\bigl(\tr(X)I-X\bigr).
\]
On any nonzero traceless matrix the first identity in \eqref{eq:5} gives $(ab)^2=1$.
Conversely, if $ab=\pm1$, the identity follows from \eqref{eq:3}.
A basis change of determinant $\lambda$ replaces the coefficients by $\lambda a,\lambda^{-1}b$.
Thus we may take them to be $1,\varepsilon$, where $\varepsilon=ab$.

Both signs give $G=\SL_3(q)$.
The kernel of conjugation consists of the scalars in $G$, so $\Gamma=\PSL_3(q)$.

To find the commutant, put $L=\ker\tr$ and $J(X)=\tr(X)I$.
Since $\Phi=\varepsilon(J-\id)$, commuting with $\Phi$ is equivalent to commuting with $J$.
Choose a matrix $X_0$ of trace one.
If $CJ=JC$, put $c=\tr C(X_0)$. Then
\[
 C(I)=cI,\qquad \tr C(X)=c\tr X .
\]
Thus $C-c\,\id$ vanishes on $I$ and has image in $L$.
Conversely, every linear map $\M/kI\to L$ gives such an operator, whose composite with $J$ in either order is zero.
The commutant therefore has dimension $1+8^2=65$.

The key to spanning these $65$ dimensions by conjugations is to construct a rank-one operator.
For $u=I+E_{12}$, direct multiplication gives
\[
 \sigma_u(X)+\sigma_{u^{-1}}(X)-2X=-2X_{21}E_{12}.
\]
The right side reads off a single entry of $X$ and returns a multiple of $E_{12}$.
Compose on the left and right with $\sigma_g$ and $\sigma_{h^{-1}}$, respectively, and divide by $-2$ to obtain
\[
 X\longmapsto\tr\bigl(X\,\sigma_h(E_{12})\bigr)\,\sigma_g(E_{12})
 \qquad(g,h\in G).
 \tag{6}\label{eq:6}
\]

The conjugates of $E_{12}$ span $L$.
Signed permutation matrices give all off-diagonal units, and
\[
 (I+E_{ji})E_{ij}(I-E_{ji})=E_{ij}+E_{jj}-E_{ii}-E_{ji}
\]
gives the diagonal differences.
The trace pairing is nondegenerate on $\M$ and $L^\perp=kI$.
Thus the matrices in $L$ give all the linear functionals on $\M/kI$ by trace pairing.
Taking linear combinations independently in the two factors of \eqref{eq:6} gives all $64$ matrix units of $\operatorname{Hom}_k(\M/kI,L)$.
Adjoining the identity proves the second equality in \eqref{eq:5}.

In characteristic three we have $I\in L$ and $J^2=0$.
Here $\Phi$ has just one eigenvalue, $-\varepsilon$, and its commutant still has dimension $65$.

\section{A cross product hidden in dimension forty-five}\label{sec:3}

\subsection{Traces of products and conjugations}\label{sec:3.1}

In the $45$-dimensional example the traceless matrices split into two nonisomorphic absolutely simple modules.
The operator $\Phi$ acts by a scalar on each.
The identity element and an involution will each give one equation in these two unknowns.

We derive the equations in arbitrary dimension.
Write $\tr$ for trace on $V$ and $\Tr$ for trace on $\M$.
In dual bases \eqref{eq:4} reads
\[
 \Phi(E_{cd})_{ab}=\sum_i S^{adi} T_{bci}.
 \tag{7}\label{eq:7}
\]
Interchanging $a,d$ and $b,c$ gives two sign changes which cancel.
Thus $\Phi$ is self-adjoint for the trace pairing $\tr(XY)$.
If $\Phi(I)=dI$, it follows that $\tr\Phi(X)=d\tr X$.

For each $g$ preserving the two products we have
\[
 g\Phi(g)=\Phi(g^{-1}).
 \tag{8}\label{eq:8}
\]
Indeed, on substituting \eqref{eq:7} on the left we may use the invariance of $S$ to write
$\sum_{r,d}g_{ar}g_{cd}S^{rdi}=\sum_j S^{acj}(g^{-1})_{ij}$.
Multiply by $T_{bci}$, sum over $c,i$ and interchange two pairs of indices to obtain the right side.

For $t\in G$ with $t^2=I$, choose a basis in which $t$ is diagonal with entries $t_a=\pm1$.
Equations \eqref{eq:7} and \eqref{eq:8} give
\[
 \begin{aligned}
 \Tr(\Phi\sigma_t)
 &=\sum_{a,b,i}t_at_b S^{abi}T_{bai}\\
 &=-\tr\bigl(t\Phi(t)\bigr)=-\tr\Phi(t)=-d\tr t .
 \end{aligned}
 \tag{9}\label{eq:9}
\]
In particular, $t=I$ gives $\Tr\Phi=-nd$.

\subsection{Three eigenvalues in dimension forty-five}\label{sec:3.2}

Take the dual $45$-dimensional modules $V,V^\vee$ for $H=3.\ON$ over $\F_7$.
We use the invariant forms of Ryba~\cite[\S\S2--3, Theorem~7.11 and \S8]{R}.
The first can also be found in the \href{https://gaetan.chenevier.perso.math.cnrs.fr/ALG1/ATLAS.pdf\#page=166}{\emph{Atlas} entry for $\ON$}.
We need two decompositions from~\cite[\S2.1]{HHM}, where brackets denote a composition multiplicity or the formal sum of composition factors,
\[
 [\Lambda^2 V:V^\vee]=1,\qquad
 [\M]=[1]+[M_{406}]+[M_{1618}].
\]
The subscripts are the dimensions of absolutely simple modules.
Each nonzero invariant form gives a surjection $\Lambda^2 V\to V^\vee$.
Since $V^\vee$ occurs just once in the exterior square, the invariant forms span a line.
The same holds on the dual side.

Choose nonzero forms $T,S$ on the two lines.
Schur's lemma gives $\Phi(I)=dI$.
To decide whether $d$ vanishes we regroup the four free indices of \eqref{eq:7}, taking $(a,d)$ as the row and $(b,c)$ as the column.
The resulting matrix $\Rop$ represents the composite
\[
 V\otimes V \xrightarrow{\ T\ } V^\vee \xrightarrow{\ S\ } V\otimes V,
 \qquad S(e^i)=\sum_{a,d} S^{adi}e_a\otimes e_d .
\]
Figure~\ref{fig:indices} illustrates the change in the way we read the same tensor.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \begin{scope}[xshift=-3.1cm]
    \coordinate (s) at (-.92,0); \coordinate (t) at (.92,0);
    \draw (s)--node[above=1pt] {$i$}(t);
    \draw (s)--(-1.62, .81) node[above] {$a$}
          (s)--(-1.62,-.81) node[below] {$d$}
          (t)--( 1.62, .81) node[above] {$b$}
          (t)--( 1.62,-.81) node[below] {$c$};
    \node[solidpoint,label={[label distance=1pt]left:$S$}] at (s) {};
    \node[openpoint,label={[label distance=1pt]right:$T$}] at (t) {};
    \node at (0,-1.62) {$\Phi(E_{cd})_{ab}$};
  \end{scope}
  \begin{scope}[xshift=3.1cm]
    \coordinate (s) at (0,.45); \coordinate (t) at (0,-.45);
    \draw (s)--node[right] {$i$}(t);
    \draw (s)--(-1.28, .81) node[above] {$a$}
          (s)--( 1.28, .81) node[above] {$d$}
          (t)--(-1.28,-.81) node[below] {$b$}
          (t)--( 1.28,-.81) node[below] {$c$};
    \node[solidpoint] at (s) {}; \node[above=2pt] at (s) {$S$};
    \node[openpoint] at (t) {}; \node[below=2pt] at (t) {$T$};
    \node at (0,-1.62) {$\mathcal R_{ad,bc}$};
  \end{scope}
\end{tikzpicture}
\caption{Two readings of \eqref{eq:7}. The row indices lie above and the column indices below, with $c,d$ read from right to left in the first diagram. The second shows the factorization through $V^\vee$.}
\label{fig:indices}
\end{figure}

The first map is onto. The second is injective with image in the alternating tensors.
Composing in the reverse order gives entries $\sum_{a,b}T_{abj}S^{abi}$, the transpose of $\Phi(I)$.
If $d=0$, the image of $S$ lies in the kernel of $T$.
In odd characteristic the alternating tensors identify naturally with $\Lambda^2 V$.
Both the kernel of $T$ on this space and the quotient by the kernel would then contain a copy of $V^\vee$, contrary to multiplicity one.

We may therefore scale $S$ so that $d=2$.
Ryba's outer involution takes our representation to its dual.
It is realized by $g\mapsto Dg^{-\transpose}D^{-1}$ for some invertible $D:V^\vee\to V$.
Squaring the involution shows that $D^\transpose$ is proportional to $D$, whence $D^\transpose=\pm D$.
The dimension is odd, so $D$ is symmetric.
Uniqueness of the invariant line gives $S=cT(D-,D-,D-)$.
Replacing $(T,S,D)$ by $(c^{-1}T,cS,cD)$ gives the standard pair
\[
 S_0(\alpha,\beta,\gamma)=T_0(D\alpha,D\beta,D\gamma),
 \qquad \Phi_0(I)=2I .
 \tag{10}\label{eq:10}
\]

Now consider $\M$.
Since $7\nmid45$, the scalars and the traceless matrices form an orthogonal direct sum.
A degenerate simple submodule of $L$ would lie in its own orthogonal complement, and the quotient by that complement would be its dual.
This would give two composition factors of equal dimension, contrary to $406\ne1618$.
Taking orthogonal complements therefore gives $L=M_{406}\perp M_{1618}$.
Write $u,v$ for the scalars by which $\Phi_0$ acts on the two summands.

The \href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/3.ON.html}{$7$-modular table of the triple cover} gives the following Brauer character values at the identity and an involution.
\begin{center}
\setlength{\tabcolsep}{1em}
\begin{tabular}{*{4}{W{c}{4.2em}}}
\toprule
Element & $V$ & $M_{406}$ & $M_{1618}$\\
\midrule
$1$ & $45$ & $406$ & $1618$\\
$t$ & $-3$ & $6$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
Substituting the two rows in \eqref{eq:9} gives the equations over $\F_7$
\[
 2+406u+1618v=-90,\qquad 2+6u+2v=6 .
\]
The first gives $v=-1$, and the second then gives $u=1$.
Thus
\[
 \setlength{\tabcolsep}{1em}
 \begin{tabular}{*{4}{W{c}{4.2em}}}
 \toprule
 Operator & $kI$ & $M_{406}$ & $M_{1618}$\\
 \midrule
 $\Phi_0$ & $2$ & $1$ & $-1$\\
 $\id+J$ & $46$ & $1$ & $1$\\
 \bottomrule
 \end{tabular}
 \tag{11}\label{eq:11}
\]
Since $46=4$ in characteristic seven, comparison by columns gives $\Phi_0^2=\id+J$.
The eigenvalues are distinct, so commuting with $\Phi_0$ amounts to acting independently on the three eigenspaces.
By the density theorem the group algebra $kH$ maps onto the full matrix algebra on each summand.
The three kernels are distinct maximal two-sided ideals.
The Chinese remainder theorem lets us prescribe all three images independently.
Thus the conjugations by $H$ span the commutant, proving \eqref{eq:5}.
Absolute simplicity of the three modules gives the result over every finite extension.

\subsection{Recovering three dimensions inside forty-five}\label{sec:3.3}

The \href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/ON.html}{list of maximal subgroups of $\ON$} contains $4^3.L_3(2)$.
The elements of the normal $4^3$ whose squares are one form a group $K\cong C_2^3$.
Each involution has a unique lift of order two to the triple cover.
These lifts together with the identity again form a group of order eight.

The normalizer acts transitively on the seven nontrivial linear characters of $K$.
Indeed, a nontrivial action of $L_3(2)$ on $K$ gives all of $\GL_3(2)$.
If the action were trivial, the maximal subgroup would be the centralizer of each nonidentity element of $K$.
All involutions in $\ON$ are conjugate.
An element taking one of these seven involutions to another would normalize the maximal subgroup and hence belong to it, a contradiction.

Let $P=\frac18\sum_{t\in K}t$ be the projection onto $W=V^K$.
Averaging the Brauer character in the preceding table over the integers, we obtain
\[
 \dim W=\frac{45+7(-3)}8=3 .
\]
Each of the other seven weight spaces has dimension six.
Since $K$ preserves both products, the weight of a product is the sum of the weights of its factors (Figure~\ref{fig:weights}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \coordinate (a) at (0,2.1);
  \coordinate (b) at (-1.81865,-1.05);
  \coordinate (c) at (1.81865,-1.05);
  \coordinate (d) at ($(a)!.5!(b)$);
  \coordinate (e) at ($(b)!.5!(c)$);
  \coordinate (f) at ($(c)!.5!(a)$);
  \draw (a)--(b)--(c)--cycle (a)--(e) (b)--(f) (c)--(d);
  \draw (0,0) circle[radius=1.05cm];
  \node[solidpoint,label=above:$u$] at (a) {};
  \node[solidpoint,label=left:$v$] at (b) {};
  \node[solidpoint,label=right:$w$] at (c) {};
  \node[solidpoint,label=left:{$u+v$}] at (d) {};
  \node[solidpoint,label=right:{$w+u$}] at (f) {};
  \node[solidpoint,label=below:{$v+w$}] at (e) {};
  \node[solidpoint] at (0,0) {};
  \node at (.55,0) {$\eta$};
\end{tikzpicture}
\caption{The Fano plane of nonzero weights of $K$, with $\eta=u+v+w$. Two distinct weights add to the third on their line, with the circle counting as a line. Equal weights add to zero.}
\label{fig:weights}
\end{figure}

The fixed space in the dual identifies with $W^\vee$.
Since products of fixed vectors are fixed, restriction gives forms $a\det,b\det^\vee$ on $W,W^\vee$.
We can read off $ab$ from $P$.

The operator $\Phi_0(P)$ commutes with the normalizer and has the same trace on all seven nontrivial weight spaces.
These seven traces sum to zero in characteristic seven.
Hence
\[
 \tr_W\!\left(\Phi_0(P)|_W\right)
 =\tr\Phi_0(P)=2\tr P=6 .
\]
Expanding $P$ in a basis of $W$ and its dual shows by \eqref{eq:4} that the left side is the trace of $\Phi_W(I_W)$.
By Section~\ref{sec:2} this trace is $6ab$, so $ab=1$.
We have recovered the ordinary three-dimensional cross product.

\section{From the products to a simple group}\label{sec:4}

Suppose that the two products satisfy \eqref{eq:5} and that $n>3$.
We first study the conjugation action on traceless matrices.
We then use this action to determine which decompositions of $V$ the group $G$ can preserve.
The link between the two spaces is the rearrangement of indices in Section~\ref{sec:3.2}.

\subsection{Irreducibility and the rank after rearrangement}\label{sec:4.1}

By \eqref{eq:5}, $J=\Phi^2-\mathrm{id}$ commutes with $\Phi$ and is therefore a linear combination of conjugations.
This observation gives a direct proof that $G$ acts absolutely irreducibly on $V$.

Extend scalars to the algebraic closure.
If $U$ is a nonzero invariant subspace of $V$, the matrices whose images lie in $U$ form a subspace invariant under conjugation and hence under $J$.
Choose $0\ne x\in U$ and a covector $\alpha$ with $\alpha(x)=1$.
The image of $x\otimes\alpha$ lies in $U$, so the image of $J(x\otimes\alpha)=I$ also lies in $U$.
Thus $U=V$.

Since $\Phi^2$ is the identity on traceless matrices, both products are nonzero.
The products $x\times y$ span a nonzero invariant subspace of $V^\vee$, hence all of $V^\vee$.
Similarly, the products $\alpha\star\beta$ span $V$.

The matrix $\Phi(I)$ is fixed by $G$ and is therefore scalar.
Using the self-adjointness of $\Phi$ and \eqref{eq:3}, we obtain
\[
 \Phi(I)=dI,\qquad \operatorname{tr}\Phi(X)=d\operatorname{tr}X,\qquad d^2=n+1.
 \tag{12}\label{eq:12}
\]
The rearrangement of \eqref{eq:7} in Section~\ref{sec:3.2} gives the operator $\mathcal R$.
It is the composite of the surjection $T$ followed by the injection $S$.
Their composite in the opposite order is $dI$.
Thus
\[
 \operatorname{rank}\mathcal R=n,\qquad \mathcal R^2=d\mathcal R,\qquad
 \mathcal R|_{\mathrm{Sym}^2 V}=0.
 \tag{13}\label{eq:13}
\]

It follows that $\Phi\notin\langle\mathrm{id},J\rangle$.
Indeed, the rearrangement takes $\mathrm{id}$ to the operator $s$ that interchanges the two tensor factors, and $J$ to the identity matrix.
If $\Phi$ were a linear combination of $\mathrm{id}$ and $J$, then $\mathcal R$, which vanishes on symmetric tensors, would be a nonzero multiple of $I-s$.
Its rank would be $\binom n2$, greater than $n$ for $n>3$.

In dimension four every nonzero alternating trilinear form is the contraction of a volume form with a nonzero vector.
This vector lies in the radical of the trilinear form, making the radical a nonzero proper invariant subspace, contrary to irreducibility.
Henceforth $n\ge5$.

\subsection{The two constituents of the traceless quotient}\label{sec:4.2}

On $L=\ker\operatorname{tr}$ we have $\Phi^2=\mathrm{id}$, and the radical of the trace pairing is precisely $L\cap kI$.
We shall prove that
\[
 D_0=L/(L\cap kI)=U\perp B,\qquad
 [\mathcal M]=\tau[1]+[U]+[B],\qquad
 \tau=1+\mathbf1_{p\mid n}.
 \tag{14}\label{eq:14}
\]
Here $U$ and $B$ are the $+1$ and $-1$ eigenspaces of $\Phi$ on $D_0$, respectively.
We shall show that they are nontrivial, nonisomorphic, absolutely simple $\Gamma$-modules.
Every invariant subspace of $D_0$ is then a sum of orthogonal summands and is therefore nondegenerate.
In studying subspaces below we may extend the representation to the algebraic closure.

\paragraph{The case $p\nmid n$.}
Here $d\ne\pm1$, and we have the orthogonal decomposition
\[
 \mathcal M=kI\perp U\perp B.
 \tag{15}\label{eq:15}
\]
If either $U$ or $B$ were zero, $\Phi$ would be a linear combination of $\mathrm{id}$ and $J$, contrary to Section~\ref{sec:4.1}.
Arbitrary linear transformations chosen independently on the three summands give an element of the commutant of $\Phi$.
By \eqref{eq:5} the image of the group algebra is exactly the direct sum of these three full matrix algebras.
Hence the summands are absolutely simple and pairwise nonisomorphic.

\paragraph{The case $p\mid n$.}
By \eqref{eq:12}, $d=\pm1$.
Replacing $S$ by $-S$ takes $\Phi$ to $-\Phi$ and interchanges the two eigenspaces while preserving \eqref{eq:5}.
We may therefore assume $d=1$.
Now $J^2=0$ and $(\Phi-\mathrm{id})J=0$.
Thus, apart from the $-1$ eigenspace $B$, we have only the generalized eigenspace $A=\ker(\Phi-\mathrm{id})^2$.
Expanding the square on $A$ gives
\[
 \mathcal M=A\perp B,\qquad
 \Phi|_A=\mathrm{id}+\tfrac12J,\qquad \Phi|_B=-\mathrm{id}.
 \tag{16}\label{eq:16}
\]
If $B=0$, then \eqref{eq:16} gives $\Phi=\mathrm{id}+J/2$, contrary to Section~\ref{sec:4.1}.
By \eqref{eq:9} the difference $\dim A-\dim B$ vanishes in $k$, and the two dimensions sum to $n^2$.
Thus both are divisible by $p$.
In particular, $U=(A\cap L)/kI$ has dimension $\dim A-2\ge1$.

Choose a basis of $A$ with $I$ first, a matrix of trace one last and traceless matrices in between.
The operator $J$ sends the last basis vector to the first and kills all the others.
Its commutant consists precisely of the matrices of the form
\[
 \begin{pmatrix} c & * & *\\ 0 & M & *\\ 0 & 0 & c\end{pmatrix}.
 \tag{17}\label{eq:17}
\]
The middle block $M$ is the transformation induced on $U$.
It can be chosen independently of the transformation on $B$ and of $c$.
By \eqref{eq:5}, $U$ and $B$ are nonisomorphic, nontrivial, absolutely simple modules.
The scalar actions at the two ends come from $kI$ and $\mathcal M/L$, respectively, each contributing one trivial composition factor.

\subsection{Permuting direct summands}\label{sec:4.3}

Suppose $V$ is a direct sum of $s>1$ spaces of dimension $m$ and $G$ permutes the summands.
In $D_0$ the sum of the off-diagonal blocks and the space of traceless block diagonal matrices modulo scalars are two nonzero invariant direct summands.
The latter has dimension $sm^2-\tau$.
The off-diagonal blocks therefore fill one eigenspace, of sign $\epsilon$ say.
For indices $c,d$ in different blocks we have
\[
 \Phi(E_{cd})=\epsilon E_{cd}+\lambda I.
\]
By alternation $\Phi(E_{cd})e_c=(e_c\times e_c)\star e^d=0$, so $\lambda=0$.

In \eqref{eq:7} take $(a,d)$ as the row index and $(b,c)$ as the column index.
For both rows and columns retain just the unordered pairs of indices in different blocks, choosing one ordering of each pair.
When computing any entry we can order the row indices so that $d$ and $c$ lie in different blocks.
Reversing the order changes only the sign.
The formula for $\Phi(E_{cd})$ now shows that the submatrix is diagonal with entries $\pm1$.
Its rank is
\[
 \binom s2m^2=\frac{n(n-m)}2>n,
\]
since $n\ge5$ and $m\le n/2$ imply $n-m\ge3$.
This contradicts $\operatorname{rank}\mathcal R=n$ in \eqref{eq:13}.

\subsection{Permuting tensor factors}\label{sec:4.4}

Suppose $V$ is a tensor product of at least two spaces, each of dimension greater than one.
For each factor we have a matrix subalgebra acting on that factor alone and as the identity on the others.
Suppose $G$ permutes these subalgebras by conjugation.

First assume that none of the factor dimensions is divisible by $p$.
Decompose each matrix algebra into its scalar and traceless parts.
In $D_0$ group the resulting tensor products according to the number of traceless parts chosen, from one up to the total number of factors.
Each group gives a nonzero invariant direct summand of $D_0$.
By \eqref{eq:14} there are exactly two factors, and some group element must interchange the two spaces of traceless matrices acting on one factor alone.
Otherwise we would already have three summands.
Write $a$ for the common dimension of the two factors.

The sum of those two spaces is one simple summand.
The tensor product of the two traceless parts is the other.
Write $\epsilon$ for the sign of the latter.
Expanding the projections gives
\[
 \begin{aligned}
 \Phi(X\otimes Y)
 &=\epsilon X\otimes Y
 -\frac{2\epsilon}{a}\big(\operatorname{tr}(X)I\otimes Y+
 \operatorname{tr}(Y)X\otimes I\big)\\
 &\quad+\frac{d+3\epsilon}{a^2}\operatorname{tr}(X)\operatorname{tr}(Y)I.
 \end{aligned}
\]
Choose independent vectors $x,u$ in the first factor and independent vectors $y,v$ in the second.
Choose covectors with $\alpha(x)=\beta(v)=1$ and $\alpha(u)=\beta(y)=0$.
For $f_0=\alpha\otimes\beta$, alternation requires
\[
 \Phi((x\otimes y)f_0)(u\otimes v)+
 \Phi((u\otimes v)f_0)(x\otimes y)=0.
\]
But the formula above gives $-4\epsilon(u\otimes y)/a$ for the left side, a contradiction.

If exactly one factor has dimension divisible by $p$, consider the matrices acting as the identity on that factor and arbitrarily on the tensor product of the others.
They form an invariant subspace of traceless matrices on which the trace pairing vanishes.
Modulo scalars they give a nonzero totally isotropic submodule of $D_0$.

If at least two factor dimensions are divisible by $p$, take the sum of the spaces of traceless matrices acting on one factor alone.
For two matrices acting on the same factor, the trace of their product has a factor divisible by $p$, namely the dimension of another tensor factor.
For matrices acting on different factors, the trace of their product vanishes because it contains the individual traces.
Again we obtain a nonzero totally isotropic submodule of $D_0$.
Both cases contradict the nondegeneracy proved in Section~\ref{sec:4.2}.

\subsection{A minimal normal subgroup}\label{sec:4.5}

Since $V$ is irreducible of dimension greater than one, $\Gamma$ is nontrivial.
Choose a minimal nontrivial normal subgroup $N$ of $\Gamma$ and consider its preimage in $G$.
By Clifford's theorem, $G$ permutes transitively the isotypic components of the restriction of $V$ to this preimage.
Section~\ref{sec:4.3} shows that there is just one such component.
If its simple module occurs with multiplicity greater than one, we can write $V=V_1\otimes V_2$ with both factors of dimension greater than one.
The two matrix algebras are the linear span of the preimage and its commutant, respectively.
Both are normalized by $G$, contrary to Section~\ref{sec:4.4}.
Thus the preimage itself acts irreducibly on $V$.

A minimal normal subgroup is either elementary abelian or a direct product of isomorphic nonabelian simple groups.
In the elementary abelian case, Appendix~\ref{sec:A} constructs a basis of $\mathcal M$ from lifts of the elements of $N$ and derives a contradiction from \eqref{eq:13}.
If there are several nonabelian factors, the last terms of the derived series of their respective preimages commute with one another.
Indeed, their commutators are scalar and each last term is perfect.
Together with the scalars these terms generate the whole preimage.
A simple module for a direct product is a tensor product of simple modules for its factors, and the group permutes the corresponding matrix algebras.
This again contradicts Section~\ref{sec:4.4}.

Thus $N$ is a nonabelian simple group.
Let $\widetilde N$ be the last term of the derived series of its preimage.
It maps onto $N$, so every element of the preimage is a scalar multiple of an element of $\widetilde N$.
A scalar preserving a nonzero trilinear form must be a cube root of unity.
If a projective transformation centralizes $N$, the commutators of a lift with the elements of $\widetilde N$ define a linear character.
A perfect group has no nontrivial linear character, so Schur's lemma makes the lift itself scalar.
Consequently
\[
 N\le\Gamma\le\operatorname{Aut}(N),\qquad
 |Z(\widetilde N)|\mid3,\qquad
 (n^2-2)^2\le2|\operatorname{Aut}(N)|.
 \tag{18}\label{eq:18}
\]
For the last inequality put $u=\dim U$ and $b=\dim B$.
By \eqref{eq:14} and \eqref{eq:5},
$(n^2-2)^2\le(u+b)^2\le2(u^2+b^2)\le2|\Gamma|$.

Finally, $V$ cannot be self-dual as a $\widetilde N$-module.
Otherwise a nondegenerate invariant bilinear form, unique up to scalars, would identify $\mathcal M$ with the space of bilinear forms on $V$.
Its symmetric and alternating parts would both be preserved by $G$.
Both would remain nonzero after passing to traceless matrices and factoring out scalars.
Yet the alternating part contains the $n$-dimensional invariant subspace given by $x\mapsto T(x,-,-)$.
This subspace still has dimension $n$ in the quotient, since it is simple and nontrivial for $\widetilde N$ and thus has no trivial quotient and contains no nonzero scalars.
Its dimension is less than $\binom n2-2$, contradicting the fact that $D_0$ has only two simple summands.

\section{Identifying the group and recovering the products}\label{sec:5}

\subsection{Three pairs of candidate modules}\label{sec:5.1}

By the classification of finite simple groups~\cite{CFSG}, $N$ in \eqref{eq:18} is alternating, of Lie type or sporadic.
Its perfect central cover $\widetilde N$ has a faithful, non-self-dual simple module $V$.
Multiplication gives a surjection $\Lambda^2 V\to V^\vee$, while conjugation makes $D_0$ a direct sum of two nonisomorphic absolutely simple $\Gamma$-modules.

Appendix~\ref{sec:B} uses these restrictions for the alternating groups, groups of Lie type in defining characteristic and classical groups in cross characteristic.
Appendix~\ref{sec:C} treats the exceptional groups in cross characteristic.
The remaining small parameters and all the sporadic groups pass to Appendix~\ref{sec:D}.
For complete tables the four necessary conditions in Section~\ref{sec:D.1} leave three pairs of dual modules.
Sections~\ref{sec:D.2}--\ref{sec:D.8} exclude the cases with incomplete modular tables.

\begin{center}
\setlength{\tabcolsep}{1.16em}
\begin{tabular}{cccccc}
\toprule
$\widetilde N$ & $p$ & $n$ & Rows & $[\Lambda^2V:V^\vee]$ & Degrees in $D_0|_N$\\
\midrule
$\mathrm{Sz}(8)$ & $5$ & $14$ & $2,3$ & $1$ & $65+65+65$\\
$M_{11}$ & $11$ & $10$ & $3,4$ & $1$ & $44+55$\\
$3.\ON$ & $7$ & $45$ & $26,27$ & $1$ & $406+1618$\\
\bottomrule
\end{tabular}
\end{center}

In the first row the three composition factors are pairwise nonisomorphic and occur once each.
By Clifford's theorem each of the two simple $\Gamma$-summands of $D_0$ gives one orbit.
Dividing three factors into two orbits forces an orbit of length two, whereas $|\Gamma/N|$ divides three.

In the second row $n+1=0$ in $k$, so $d=0$.
By Section~\ref{sec:3.2}, embedding by $S$ and then contracting by $T$ gives zero.
The kernel and the quotient would each contain a copy of $V^\vee$, contrary to the multiplicity in the table.

In the last row consider the fusion of $7$-regular classes into $3.\ON{:}2$.
The sum of the two rows is constant on each fiber of the fusion, whereas neither row alone has this property.
Thus the outer automorphism interchanges the modules and cannot be realized by a linear change of basis on either one.
It follows that $\Gamma=N=\ON$.
The perfect lift already contains all scalar symmetries, so $G=3.\ON$.

The model of Section~\ref{sec:3} satisfies \eqref{eq:5} over every finite extension of $\F_7$.
The stabilizers before and after extension therefore have the same order, $|3.\ON|$.
One contains the other, so they coincide. All their matrices are defined over $\F_7$.

Now take any $45$-dimensional solution of \eqref{eq:5}.
After applying an outer automorphism of the abstract group if necessary, its representation is equivalent to the model.
An intertwining matrix satisfies linear equations over $k$.
Over the algebraic closure the solution space has dimension one and every nonzero solution is invertible.
Row reduction thus gives an invertible solution over $k$.
By Section~\ref{sec:3.2} the invariant forms on either side span a line, so in these bases
\[
 T=aT_0,\qquad S=bS_0,\qquad \Phi=ab\Phi_0 .
\]
Comparing squares on the traceless matrices gives $ab=\varepsilon=\pm1$.

\subsection{Cube classes and changes of basis}\label{sec:5.2}

A scalar change of basis $\lambda I$ multiplies the two forms by $\lambda^3,\lambda^{-3}$.
Conversely, suppose $P$ multiplies the standard forms by $c,c^{-1}$.
Take $\lambda^3=c$ in a finite extension.
Then $\lambda^{-1}P$ preserves both forms, so all its entries lie in $\F_7$.
Comparing any nonzero entry with the corresponding entry of $P$ gives $\lambda\in k$.
Thus $c$ is a cube in $k$.

The two signs are distinguished by $\Phi(I)=2\varepsilon I$.
For each sign there are exactly three classes, since $k^\times$ is cyclic of order divisible by three.
If $\xi$ generates $k^\times$, we can use $1,\xi,\xi^2$ as representatives.
Over $\F_7$ we may also use $1,2,4$.
When $3\mid f$, every element of $\F_7^\times$ is a cube in $\F_{7^f}$, so new representatives are needed.

Together with Sections~\ref{sec:2} and~\ref{sec:3} this proves Theorem~\ref{thm:classification}.\hfill$\square$

\section{The O'Nan algebra}\label{sec:6}

\subsection{Multiplication and simplicity}\label{sec:6.1}

On $V\oplus V^\vee$ retain the two products and set all mixed products of vectors and covectors equal to zero.
This gives the algebra
\[
 \begin{aligned}
 \mathcal A&=V\oplus V^\vee,\\
 (x,\alpha)(y,\beta)&=(\alpha\star\beta,\ x\times y).
 \end{aligned}
 \tag{19}\label{eq:19}
\]
It is anticommutative.
Giving $V$ degree $1$ and $V^\vee$ degree $-1$ defines a $\mathbb Z/3\mathbb Z$-grading.
We call the $90$-dimensional algebra obtained from $T_0,S_0$ the \emph{O'Nan algebra}.
Ryba~\cite[Corollaries~8.7 and~8.9]{R} constructed an action of $3.\ON{:}2$ on the sum of the dual representations.
For the multiplication in \eqref{eq:19}, the existence of an automorphism interchanging the two summands depends on the cube class of Section~\ref{sec:5.2}.

\begin{theorem}\label{thm:algebra}
Let $T=aT_0$, $S=bS_0$ with $ab=\varepsilon=\pm1$.
The $90$-dimensional algebra \eqref{eq:19} is simple.
Its grading-preserving automorphism group is $3.\ON$, and its full automorphism group is
\[
 \Aut_k(\mathcal A)\cong
 \begin{cases}
 (3.\ON)\rtimes C_2,&a\in(k^\times)^3,\\
 3.\ON,&a\notin(k^\times)^3 .
 \end{cases}
\]
\end{theorem}

\noindent\emph{Proof.}
Let $L_u$ denote left multiplication by $u$.
The composite $L_{(0,\alpha)}L_{(x,0)}$ vanishes on $V^\vee$ and sends $z\in V$ to
\[
 \alpha\star(x\times z)=-\Phi(x\otimes\alpha)z .
\]
By \eqref{eq:11}, $\Phi=\varepsilon\Phi_0$ is invertible.
These composites therefore span all linear transformations acting arbitrarily on $V$ and vanishing on $V^\vee$.

The radicals of the two products are zero, since they are proper submodules of the irreducible modules $V,V^\vee$.
Take a nonzero element of a nonzero ideal $\mathcal I$.
If it is a covector, multiplying by a suitable covector gives a nonzero vector.
Thus $\mathcal I$ always contains an element with nonzero vector component.
Applying the preceding composites to this element gives all of $V$.
The products of elements of $V$ span $V^\vee$, so $\mathcal I=\mathcal A$.

\subsection{Recovering the pairing and the grading}\label{sec:6.2}

The trace of a composite of two left multiplications gives the pairing.
Two successive left multiplications from the same summand give zero, and reversing the order of two operators preserves the trace of their product.
Hence by the preceding formula and \eqref{eq:12},
\[
 \tr_{\mathcal A}\bigl(L_{(x,\alpha)}L_{(y,\beta)}\bigr)
       =-d\bigl(\alpha(y)+\beta(x)\bigr).
 \tag{20}\label{eq:20}
\]
As $d=2\varepsilon\ne0$, every algebra automorphism preserves the symmetric pairing on the right.

To recover the two homogeneous components from multiplication, consider the linear equations in $Y\in\End_k(\mathcal A)$
\[
 (Yu)v=u(Yv)\qquad(u,v\in\mathcal A).
 \tag{21}\label{eq:21}
\]
Both projections onto $V$ and $V^\vee$ are solutions.

Take $u\in V$ and $v\in V^\vee$.
The two sides of \eqref{eq:21} lie in different summands, so both vanish.
Since both radicals are zero, the off-diagonal blocks of $Y$ vanish.

On the vector side, \eqref{eq:21} becomes $T(Yx,y,z)=T(x,Yy,z)$.
Alternation lets us move $Y$ between all three slots.
Contracting with $S$ and using \eqref{eq:7} gives $\Phi(Y)=dY$.
By \eqref{eq:11} the eigenspace for $d=2\varepsilon$ consists of scalars.
On the dual side \eqref{eq:10} brings us back to the same form and gives the same conclusion.

The two projections therefore span the solution space.
They are its only idempotents other than zero and the identity.
Every automorphism must preserve or interchange their images.
If it preserves the two summands and acts by $g$ on $V$, it must act by $g^{-\transpose}$ on $V^\vee$ by \eqref{eq:20}.
Preserving multiplication is then precisely the condition $g\in G$.
The grading-preserving automorphisms thus form $3.\ON$.

\subsection{Interchanging the two summands}\label{sec:6.3}

In the standard model $D$ is symmetric, and \eqref{eq:10} gives the involution
\[
 \tau(x,\alpha)=(D\alpha,D^{-1}x).
\]
It sends $g$ to $Dg^{-\transpose}D^{-1}$.
In particular it sends the central element $2I$ to $4I$, so it induces an outer automorphism.

For the general pair $aT_0,bS_0$ with $ab=\varepsilon$, \eqref{eq:20} forces an automorphism interchanging the two summands to have the form
\[
 (x,\alpha)\longmapsto(P^{-\transpose}\alpha,Px),
 \qquad P:V\longrightarrow V^\vee .
\]
Apply this transformation to the product of two vectors and pair the result with the image of a third. We obtain
\[
 b\,T_0(DPx,DPy,DPz)=a\,T_0(x,y,z).
\]
Repeating the calculation with three covectors, putting $Q=DP$ and using the symmetry of $D$, we get
\[
 S_0(Q^{-\transpose}\alpha,Q^{-\transpose}\beta,Q^{-\transpose}\gamma)
 =\frac ba S_0(\alpha,\beta,\gamma).
\]
Thus $Q$ multiplies the two forms by $a/b$ and $b/a$ respectively.
By Section~\ref{sec:5.2}, $a/b$ is a cube.
Conversely, if $\lambda^3=a/b$, taking $P=\lambda D^{-1}$ gives an involution interchanging the summands.
It induces the same outer automorphism on the grading-preserving subgroup as $\tau$ does in the standard model.
Since $a/b=\varepsilon a^2$, the condition is equivalent to $a$ being a cube.
This proves Theorem~\ref{thm:algebra}.\hfill$\square$

\subsection{Symmetries of the operator and the zero products}\label{sec:6.4}

\begin{corollary}
The conjugations by changes of basis that commute with $\Phi_0$ form precisely $\Gamma$.
Moreover, the set of pairs $(x,y)$ with $x\times y=0$ determines the line $kT_0$.
\end{corollary}

\begin{proof}
Let $T'$ be another alternating trilinear form.
Suppose the maps on $\Lambda^2 V$ defined by $T_0,T'$ satisfy $\ker T_0\subseteq\ker T'$.
Since $T_0$ is onto, $T'$ factors through $T_0$.
Thus $T'(x,y,z)=T_0(x,y,Yz)$ for some $Y\in\End_k(V)$.
Alternation lets us move $Y$ between the three slots, so $Y$ is scalar by Section~\ref{sec:6.2}.

If $\sigma_P$ commutes with $\Phi_0$, the rearranged matrix $\Rop$ is the same before and after the basis change.
Since the second map in the composite is injective, the first map has the same kernel.
Thus $T_0$ changes by a scalar factor.
Since the first map is onto, the factor for $S_0$ must be its reciprocal.
By the cube class argument of Section~\ref{sec:5.2}, $P$ is a scalar multiple of an element of the common stabilizer.

For the second assertion put $K_T=\ker(T_0:\Lambda^2 V\to V^\vee)$.
If the decomposable bivectors in $K_T$ span $K_T$, every $T'$ with the same zero products satisfies $K_T\subseteq\ker T'$ and hence is proportional to $T_0$.
By~\cite[\S2.1]{HHM}, $K_T$ is a simple module of dimension $945$.
The orbit of any one nonzero decomposable bivector in it will therefore span $K_T$.

We can find such a bivector in the weight spaces of Section~\ref{sec:3.3}.
Fix a nonzero vector $x$ in one of the seven six-dimensional spaces and let $y$ vary in the same space.
The square of the weight is trivial, so $x\times y$ lies in the three-dimensional space $W^\vee$.
The kernel of $y\mapsto x\times y$ has dimension at least three.
Choose $y$ in the kernel outside $kx$. Then $0\ne x\wedge y\in K_T$.
\end{proof}

\section{Further questions}\label{sec:7}

\begin{conjecture}
Over every $\F_{7^f}$, the invertible linear transformations preserving the zero-product relation induce precisely the group $\ON$ on projective space.
\end{conjecture}

By Section~\ref{sec:6.4} the group in question is the projective image of the stabilizer of the line $kT_0$.
If this stabilizer also preserves $kS_0$, the two multipliers are reciprocal since $\Phi_0(I)=2I$.
Section~\ref{sec:5.2} would then give the conjecture.

\begin{question}
Section~\ref{sec:3.3} gives a six-dimensional subalgebra $W\oplus W^\vee$ as the fixed subalgebra of a group of order eight.
Does every graded subalgebra isomorphic to it arise in this way?
How many orbits do these subalgebras form under the automorphism group?
\end{question}

\begin{conjecture}
Two copies of the six-dimensional subalgebra of Section~\ref{sec:3.3} can generate the entire standard O'Nan algebra.
\end{conjecture}

\section*{Appendices}
\addcontentsline{toc}{section}{Appendices}
\subsection*{Computational material}
\addcontentsline{toc}{subsection}{Computational material}

The character calculations use \href{https://www.gap-system.org/}{GAP} 4.15.0 and \href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/}{CTblLib} 1.3.11.
The programs and instructions for reproducing the calculations are at \url{https://github.com/SyrinxQwQ/ONan}.
From the root directory of the repository, \href{https://github.com/SyrinxQwQ/ONan/blob/main/verify.py}{\texttt{python -B verify.py}} runs the following three calculations in order.
\begin{center}
\small
\setlength{\tabcolsep}{1.1em}
\begin{tabularx}{\linewidth}{L{8.2em}lY}
\toprule
Programs & Sections & Calculations\\
\midrule
\href{https://github.com/SyrinxQwQ/ONan/blob/main/tables.g}{\texttt{tables.g}}
& 3.2, 5, D.1, D.2, D.4 & Traces at involutions, candidate modules,\newline class products and cyclic defect blocks\\[3pt]
\href{https://github.com/SyrinxQwQ/ONan/blob/main/restrictions.g}{\texttt{restrictions.g}}\par
\href{https://github.com/SyrinxQwQ/ONan/blob/main/restrictions.py}{\texttt{restrictions.py}}
& D.3, D.5, D.6 & Subgroup multiplicities, defect zero characters and exterior squares\\[3pt]
\href{https://github.com/SyrinxQwQ/ONan/blob/main/monster.g}{\texttt{monster.g}}\par
\href{https://github.com/SyrinxQwQ/ONan/blob/main/monster.py}{\texttt{monster.py}}
& D.7, D.8 & Restrictions to centralizers, block support\newline and fixed-space multiplicities\\
\bottomrule
\end{tabularx}
\end{center}

\subsection*{Common lemmas}
\addcontentsline{toc}{subsection}{Common lemmas}

Throughout the appendices we use the notation of Section~4 and work over an algebraic closure. The arguments on conjugate differences, missing weights and the coset bound use the perfect cover $\widetilde N$ of the nonabelian simple group $N$ from Section~4.5.

\subsubsection*{Conjugate differences and root group counts}

Suppose that $\Gamma$ acts on a set of points. Assign to each point $x$ a matrix $M_x$ such that $M_{\gamma x}=\gamma(M_x)$, where $\gamma$ acts on matrices by conjugation. The differences $M_x-M_y$ within an orbit have trace zero. If some $M_x$ is nonscalar, its differences from its $\widetilde N$-conjugates cannot all vanish in $D_0$. Otherwise these differences would be scalar and would define a homomorphism from a perfect group to the additive group of the field. They would all vanish, contrary to Schur's lemma.

Suppose one family has $v$ points and a second family spans a space of traceless matrices of dimension at most $w$. If the differences from the first family and the matrices in the second span nonzero invariant subspaces of $D_0$ orthogonal under the trace pairing, each subspace must be one of the two simple summands. The differences from the first family span at most $v-1$ dimensions. Hence
\[
 n^2-\tau\le(v-1)+w,\qquad n^2-1\le v+w.
\]

For example, let $\Gamma$ permute a family of root groups $X=\{t_X(a):a\in\mathbb F_Q\}$ with $p\nmid Q$. For each group form the averaging projection $P_X=Q^{-1}\sum_a t_X(a)$ and the differences $t_X(a)-t_X(b)$ for nonzero parameters in that group. Suppose conjugation induces all scalar multiplications on the parameters of $X$, even when required to stabilize another root group $Y$. Then $\operatorname{tr}(P_Yt_X(a))$ is independent of $a\ne0$, so the two families are orthogonal. Assume $Q>2$ and that each root group acts nontrivially and has a nonzero fixed vector. Then each averaging projection is nonscalar, and the parameter differences include nonscalar matrices, as one sees by comparing the action on a fixed vector with that on a nontrivial additive weight space. If $p\mid Q-1$, the sum over all nonzero parameters in a root group belongs to the span of its parameter differences. This sum is $QP_X-I$, so its conjugate differences give a nonzero intersection of the two summands. Thus $p\nmid Q-1$.

Let $C$ consist of the nonzero parameters, each labeled by its root group. Summing coefficients within each root group gives a surjection from the permutation module $kC$ onto the permutation module on the root groups. Its kernel is the direct sum of the augmentation subspaces for the individual root groups. The parameter differences come from this kernel and the conjugate differences of the averages come from the augmentation subspace of the quotient. The sum of their dimensions is at most $|C|-1$, so $n^2-1\le |C|$. On restriction to an abelian subgroup of order prime to $p$, taking weight spaces is exact. Thus the multiplicity of any nontrivial weight in $\mathcal M$ is at most its multiplicity in $kC$, since passing to differences and factoring out scalars affect only the trivial weight.

\subsubsection*{The missing-weight lemma and two injections}

Let an abelian subgroup of order prime to $p$ give a decomposition $V=\bigoplus_a V_a$, with weights written additively. Suppose a $\Gamma$-set $C$ carries an equivariant family of matrices as above, at least one of which is nonscalar. If a nonzero weight $a-b$ is missing from the permutation module $kC$, it is also missing from the submodule spanned by differences of matrices within orbits. The image of this submodule in $D_0$ contains at least one simple summand, so the matrix weight space for $a-b$, if nonzero, lies entirely in the other summand.

Take $0\ne x\in V_a$ and $f\in V_b^\vee$, extending $f$ by zero on all other weight spaces. Lifting the equality in $D_0$ to the matrix space gives $\Phi(x\otimes f)=\pm x\otimes f+\lambda I$. Applying both sides to $x$ gives $\lambda=0$ since $x\times x=0$ and $f(x)=0$. Thus for $y\in V_b$,
\[
 (x\times y)\star f=\Phi(x\otimes f)y=\pm f(y)x.
\]
Varying $f$ recovers $x\otimes y$ linearly from the product. Hence the map $V_a\otimes V_b\to V_{-a-b}^\vee$ is injective. If $a+b=c+d'$, the weights $a-b,c-d',a-d'$ are all missing and $b\ne d'$, the two images also form a direct sum. Indeed, the left inverse for the second pair uses $f\in V_{d'}^\vee$. On the image of the first pair the absence of $a-d'$ gives $\pm f(y)x=0$.

\paragraph{A matrix example.}
Suppose the weights are labeled by $3\times s$ matrices with $s\ge3$. If all weights of rank at least three are missing from the permutation module and nonzero weights of the same rank have equal multiplicity in $V$, then only ranks zero and one occur in $V$. To see this, place the multiplication matrices of a cubic field extension in the first three columns. The difference of any two distinct elements has rank three. Choose two disjoint pairs of nonzero field elements, each with sum one. If the multiplicity of rank three were $h>0$, the two injections would give $2h^2\le h$. Now take $\operatorname{diag}(1,1,0)$ and $E_{13}+E_{31}$. Their sum and difference both have rank three, excluding rank two as well.

\subsubsection*{The block lemma and direct sums of trilinear forms}

Let an abelian subgroup of order prime to $p$ give a weight decomposition, and partition the nonzero weights into $h\ge2$ blocks. Write the resulting decomposition as
\[
 V=Z\oplus E_1\oplus\cdots\oplus E_h .
\]
Here $Z$ is the zero weight space. Suppose each block has dimension $e$ and each nonzero weight has multiplicity at most $m$. If neither $T$ nor $S$ has a term involving two distinct nonzero blocks in the corresponding decompositions, then
\[
 \boxed{\ h\le\lfloor(e+m)/2\rfloor\dim Z\ }.
\]

Every nonzero block satisfies $T(Z,E_i,E_i)\ne0$. Otherwise a nonzero vector in $E_i$ and a nonzero covector from another block would give a traceless rank-one matrix sent to zero by $\Phi$, contrary to \eqref{eq:5}.

For $x$ of nonzero weight $a$, the contraction $T(x,-,-)$ has rank at most $e+m$. It involves only the block of $x$ and the zero weight space. The weight paired with zero must be $-a$, so at most $m$ independent covectors on $Z$ occur. All vectors whose contractions have rank at most $e+m$ span a nonzero $G$-submodule and hence span $V$. Choose some of them whose zero weight components form a basis of $Z$.

For one such vector write $z$ for its zero weight component. Whenever $T(z,E_i,E_i)\ne0$, the contraction of the chosen vector has rank at least two on $E_i$. Indeed, only $z$ contributes on a pair of opposite weights, so the other components cannot cancel its contribution. There are no cross terms between blocks, so each basis vector of $Z$ contributes to at most $\lfloor(e+m)/2\rfloor$ blocks. Together they must account for all $h$ blocks, proving the bound.

\paragraph{Direct sums of trilinear forms.}
As in Section~\ref{sec:6.2}, if $T(Yx,y,z)=T(x,Yy,z)$, then $Y$ can be moved freely among the three arguments. Contracting this equality with $S$ gives $\Phi(Y)=dY$ by \eqref{eq:7}. If $p\nmid n$, then $Y$ is scalar by \eqref{eq:15}. If $p\mid n$, the relation $\Phi^2=\mathrm{id}+J$ gives $\operatorname{tr}Y=0$. The same argument applies to $Y^2$, so $\operatorname{tr}(Y^2)=0$. Polarization shows that all such matrices are pairwise orthogonal under the trace pairing. Their images in $D_0$ span a totally isotropic invariant subspace, which must be zero. Thus $Y$ is always scalar. If $T$ split over a nontrivial direct sum, the projection onto either summand could be moved among the three arguments, a contradiction.

\subsubsection*{The coset bound}

Let $\Omega$ be a transitive $\Gamma$-set with point stabilizer $H$, and let $r$ be the number of orbits on ordered pairs. Write $P_0$ for the augmentation subspace of $k\Omega$. Restrict equivariant maps $k\Omega\to\mathcal M$ to $P_0$ and then pass to $D_0$. Project the resulting maps onto $U$ and $B$, and let $a_0,b_0$ be the dimensions of the spaces spanned by the respective families of maps. Then
\[
 \dim\operatorname{End}_H(V)=1+a_0+b_0,\qquad
 a_0^2+b_0^2\le r-1.
\]

Here the action of $H$ on $V$ is understood via its inverse image. An equivariant map is determined by its value at one point. By the lemma on conjugate differences, the kernel of taking differences and passing to the quotient consists precisely of the constant scalar families. The two components lift separately using the projections onto the generalized eigenspaces of $\Phi$. Choose a basis of maps for each component. Together they give a surjection from $P_0$ onto $U^{a_0}\oplus B^{b_0}$, since otherwise a simple quotient would give a linear relation among the basis maps. The invariant bilinear forms on the target remain independent upon pullback and are given by trace pairings between the lifts. There are only $r$ independent invariant forms on $k\Omega$, and the all-ones form vanishes on $P_0$. This proves the inequality. If every orbit on ordered pairs is invariant under reversal, all these forms are symmetric, so $a_0$ and $b_0$ are each at most one.

\appendix
\section{An abelian minimal normal subgroup}\label{sec:A}

\subsection{The two orbit lengths}\label{sec:A.1}

In the notation of Section~\ref{sec:4.5}, suppose that $N$ is abelian. Over the algebraic closure choose a lift $P_v\in G$ of each $v\in N$, with $P_0=I$. The commutator of two lifts is a scalar preserving $T$ and is therefore a cube root of unity. This gives a nondegenerate alternating pairing, since any lift of an element of the radical commutes with the entire inverse image and must be scalar. Thus $p\ne3$ and $N$ is an elementary abelian $3$-group. Fix a primitive cube root of unity $\zeta$ and write the commutator as $\zeta^{[v,w]}$.

The matrices $P_v$ have distinct weights under conjugation and are therefore linearly independent. They also span the full matrix algebra by irreducibility of the inverse image. Hence $|N|=n^2$ and $n=3^a$ with $a\ge2$. All $P_v$ except $I$ have trace zero. Let $H$ be the image of $\Gamma$ acting on $N$ by conjugation. Then $H\le\mathrm{Sp}_{2a}(3)$. By \eqref{eq:15} the nonzero labels form exactly two orbits. Write $\Omega$ for the orbit with positive sign and $r$ for its length. Since $P_v$ pairs nontrivially only with $P_{-v}$, we have $\Omega=-\Omega$.

On the tensor square let $s$ interchange the factors and put $C_v=P_v\otimes P_v^{-1}$ and $A=\sum_{v\in\Omega}C_v$. The multiplication law and the trace-dual basis $P_v^{-1}/n$ give
\[
 C_v C_w=\zeta^{[v,w]} C_{v+w},\qquad
 s=\frac1n\sum_v C_v .
\]
Rearrange $\Phi=-\mathrm{id}+(d+1)J/n+2\operatorname{pr}_U$ as in Section~\ref{sec:3.2}. The three operators $\mathrm{id},J,\operatorname{pr}_U$ give $s,I,A/n$, respectively. For the last equality, write the projection as $X\mapsto\sum_{v\in\Omega}\operatorname{tr}(P_v^{-1}X)P_v/n$. By \eqref{eq:13},
\[
 \mathcal R=-s+\frac{d+1}{n}I+\frac2n A,\qquad
 A(I+s)=\frac{n-1-d}{2}(I+s).
 \tag{A.1}\label{eq:A.1}
\]

Now use a complex cube root of unity for the same finite Fourier sums. Put $f=1_\Omega$ and define
\[
 (\mathcal Ff)(t)=\sum_v \zeta^{[v,t]} f(v).
\]
We have $\mathcal F^2=n^2\,\mathrm{id}$. The sums are integers since $\Omega=-\Omega$, and they are constant on each of the two nonzero orbits since $H$ preserves the pairing. Write
\[
 \mathcal F f=(r-\beta)\delta_0+\beta\,\mathbf 1+c f .
\]
Transforming once more and comparing the coefficients of $f$ and $\mathbf 1$ gives $c^2=n^2$ and $r=(1-c)\beta$. Return to characteristic $p$ and compare coefficients of $C_t$ for $t\ne0$ in \eqref{eq:A.1}. The coefficient on the left is $f(t)+(\mathcal Ff)(t)/n$, while the coefficient on the right is independent of $t$. Hence $c\equiv-n\pmod p$, so $c=-n$ since $p\nmid 2n$. Thus
\[
 r=(n+1)\beta,\quad 0<\beta<n-1,\qquad 2\beta\equiv n-1-d\pmod p .
 \tag{A.2}\label{eq:A.2}
\]
The other orbit has length $(n+1)(n-1-\beta)$.

\subsection{A rational square}\label{sec:A.2}

First suppose $d\ne0$. Choose a symplectic basis of $N$ and rescale the lifts of its basis vectors to have cube one. Take a common eigenvector for the lifts of one half of the symplectic basis. The lifts of the other half generate translations carrying this vector into $n$ distinct weight spaces. Using these $n$ images as a basis, we see that up to a scalar each $P_v$ is a product of a translation and a diagonal matrix of cube roots of unity. We can therefore construct $C_v,s,A$ over the complex numbers and recover the original operators by reduction at a suitable prime ideal.

Every symplectic transformation preserving $\Omega$ induces an automorphism of the algebra spanned by the $C_v$ by permuting the indices, since the multiplication law uses only the symplectic pairing. Thus the fixed algebra for the action of $H$ on the indices is spanned by $I,s,A$. The Fourier formula gives
\[
 As=\beta(I+s)-A.
\]
Consequently $A$ acts as $\beta$ on the symmetric square and satisfies an equation of degree at most two on the exterior square.

After reduction to characteristic $p$, equations \eqref{eq:13} and \eqref{eq:A.1} show that $\mathcal R$ has eigenvalues $d,0$ on the exterior square, with multiplicities $n,M-n$, respectively, where $M=n(n-1)/2$. Here $s=-I$, so $A$ also has two distinct eigenvalues with these multiplicities. The eigenvalues of the complex matrix $A$ are algebraic integers. Since reduction already gives two distinct eigenvalues, over the complex numbers there are exactly two eigenvalues $\lambda,\mu$, again with multiplicities $n,M-n$. The matrix $A$ is Hermitian with entries in the third cyclotomic field. Its characteristic polynomial therefore has real coefficients in that field, hence rational coefficients. The two multiplicities are distinct, so each eigenvalue is rational.

Since $\operatorname{tr}C_v=0$ for $v\ne0$ and $C_vC_{-v}=I$, we have $\operatorname{tr}A=0$ and $\operatorname{tr}A^2=n^2r$. Subtracting the contributions of the symmetric square and dividing by $n$ gives
\[
 \lambda+\tfrac{n-3}{2}\mu=-\tfrac{n+1}{2}\beta,\qquad
 \lambda^2+\tfrac{n-3}{2}\mu^2=nr-\tfrac{n+1}{2}\beta^2 .
\]
Eliminating the weighted mean gives
\[
 (\lambda-\mu)^2=\frac{n(n+1)\beta(n-1-\beta)}{n-3}. \tag{A.3}\label{eq:A.3}
\]
In particular, the right side must be the square of a rational number.

\subsection{The classification of affine groups of rank three}\label{sec:A.3}

The action of $H$ on $N$ is irreducible since $N$ is a minimal normal subgroup. Thus $N\rtimes H$ is a primitive affine group of rank three. We use Liebeck's classification \cite{L} and list the subdegrees in the notation of Skresanov \cite[Theorem~3 and Tables~1, 5 and 6]{Sk}.

\paragraph{Class A1.}
Here $H\le\Gamma L_1(3^{2a})$. Its subgroup of field scalars has order at most $n+1$. Indeed, let $\alpha$ generate this cyclic subgroup. Since the action is symplectic, $\alpha^{-1}$ is a Frobenius conjugate of $\alpha$ over $\mathbb F_3$. Let $b\mid2a$ be the degree of $\alpha$ over $\mathbb F_3$. Unless $\alpha=\pm1$, inversion has order two on these conjugates and must be the $b/2$-th power of Frobenius. Thus the order of $\alpha$ divides $3^{b/2}+1$. We obtain $(n^2-1)/2\le |H|\le2a(n+1)$, contrary to $3^a-1>4a$ for $a\ge3$. For $a=2$ the two orbits must each have length $40$.

\paragraph{Subdegrees divisible by $n-1$.}
In A2 one subdegree is $2(n-1)$. In A3 through A5 one is $(s+1)(n-1)$ with $n=s^m$ and $m\ge2$. In A6 with even index and A7 of plus type one is $(q^{m-1}+1)(n-1)$ with $n=q^m$. In A8, A9 and A10 one subdegree is $(q^2+1)(n-1)$, $(q^3+1)(n-1)$ and $(q^3+1)(n-1)$, respectively, with $n=q^5,q^4,q^8$ in that order. Each expression has the form $c(n-1)$ with $0<2c<n+1$, so none is divisible by $n+1$. The ground field in A11 has characteristic two.

\paragraph{Class A6 with odd index and class A7 of minus type.}
The two subdegrees are $(n+1)(q^{m-1}-1)$ and $(n+1)q^{m-1}(q-1)$, where $q$ is a power of three, $n=q^m$ and $m\ge2$. If $d=0$, then $n\equiv-1\pmod p$, and \eqref{eq:A.2} requires $\beta\equiv-1\pmod p$. The other factor $n-1-\beta$ is also congruent to $-1$. But $q^{m-1}-1\equiv-1\pmod p$ would force $p\mid q$, which is impossible. If $d\ne0$, the right side of \eqref{eq:A.3} is
\[
 \frac{n(n+1)(q^{m-1}-1)q^{m-1}(q-1)}{n-3}.
\]
Remove all factors of three from the numerator and denominator. Modulo three the remaining numerator is $1\cdot1\cdot(-1)\cdot1\cdot(-1)=1$ and the remaining denominator is $3^{a-1}-1\equiv-1$. The $3$-adic unit part of a rational square must be one modulo three, a contradiction.

\paragraph{Classes B and C.}
The tables give subdegree pairs $(16,64),(32,48),(40,40)$ in degree $3^4$ and $(104,624),(224,504)$ in degree $3^6$. The last pair was excluded in the preceding paragraph with $q=3,m=3$. In degrees $3^8$ and $3^{12}$ the respective subdegrees $1440$ and $65520$ are not divisible by $82$ and $730$, respectively. By \eqref{eq:A.2} only $n=9$ with two equal orbits remains.

\subsection{An element of order five in dimension nine}\label{sec:A.4}

Now $\beta=4$. Equation \eqref{eq:A.2} gives $d=0$, and \eqref{eq:12} gives $p=5$. Since $5\mid40$, the group $H$ contains an element $g$ of order five. It acts irreducibly on the four-dimensional space $N$ over $\mathbb F_3$, since three has order four modulo five.

Cubing the lifts gives an $H$-invariant homomorphism $N\to\mu_3$, which is therefore trivial. Use a symplectic basis to choose coordinates on $V^\vee$ and write $X=\mathbb F_3^2$. By the construction with translations and diagonal matrices in Section~\ref{sec:A.2}, we may choose representatives of the weight lines in the form
\[
 P(u,v)e_x=\zeta^{v^{\mathsf T}(x+u/2)}e_{x+u}
 \qquad(x,u,v\in X).
\]
The phase factor in the multiplication law depends only on the symplectic pairing. Thus every symplectic transformation permutes these matrices by their labels and induces an automorphism of the matrix algebra. A change of basis realizes this automorphism and is unique up to a scalar. A conjugation preserving each weight line can only multiply the representatives by the values of an additive character. By nondegeneracy some $P(u,v)$ realizes that character.

Let $Y$ be the subspace of $\Lambda^3 V^\vee$ fixed by all $P(u,v)$. The diagonal action forces the three labels of each nonzero coefficient to sum to zero. The translations leave the coefficient unchanged when all three labels are translated together. Thus the coefficients are parametrized precisely by odd functions $f$, with
\[
 T_{x,x+b,x-b}=f(b),\qquad f(-b)=-f(b),\qquad \dim Y=4 .
\]
In the dual exterior cube the corresponding fixed space is $Y^\vee$, since the order of the group of lifts is prime to five.

Replace $\zeta$ by $\zeta^{-1}$ in the nine-dimensional representation on functions. Its subspace of odd functions realizes the projective action on $Y$, as we can see on three types of generators of the symplectic group. A linear change of labels acts on $b$ by the same change. For a symmetric shear the three factors are $\zeta^{x^{\mathsf T}Bx/2}$ and its analogues at $x+b$ and $x-b$, giving the product $\zeta^{-b^{\mathsf T}Bb/2}$. For the Fourier matrix $(\zeta^{x^{\mathsf T}y})$, expand in the three positions and sum first over the translation variable. Up to a common factor the remaining kernel is $\zeta^{2b^{\mathsf T}c}=\zeta^{-b^{\mathsf T}c}$.

On the nine-dimensional function space rescale a representative of $g$ so that its fifth power is the identity. It has $1+80/5=17$ orbits on the $81$ weight lines of the matrix algebra, so its commuting algebra has dimension $17$. Each Jordan block has size at most five, and the squares of the column lengths of the partition sum to $17$. The only possibility is two blocks of sizes $5$ and $4$. The even and odd function spaces are both invariant, so $Y$ has a single block of size four. Since the actual lift preserves $T$, its eigenvalue on $Y$ is one. Write its action on $Y$ as $I+Z$.

Finally, take a symplectic transformation $h$ conjugating $g$ to $g^2$. To construct it, identify $N$ with $\mathbb F_{81}$ and let $g$ act by multiplication by a primitive fifth root of unity. The map $x\mapsto x^{27}$ conjugates this multiplication to its square. Every $g$-invariant symplectic form is of the form $\operatorname{Tr}_{81/3}(cxy^9)$ with $c^9=-c$, since the trace pairing is nondegenerate and only the ninth power among the Frobenius conjugations sends this fifth root to its inverse. The ratio of two such nonzero coefficients belongs to $\mathbb F_9^\times$. Surjectivity of the norm therefore allows us to multiply the Frobenius map by a constant to make it symplectic.

On $Y$ the conjugation still sends $I+Z$ to $(I+Z)^2$, since the two sides differ by a scalar and both are unipotent. The forms $T$ and $S$ span the fixed lines of the two dual actions, respectively, so $T\otimes S$ is a nonzero multiple of $Z^3$. Conjugation multiplies it by $2^3=3$. By naturality of contraction this change of basis conjugates $\Phi$ to $3\Phi$ on the matrix space. Yet $\mathrm{id}+J$ is invariant under every change of basis and $3^2\ne1$ in characteristic five, contradicting \eqref{eq:5}.

\section{The alternating and classical groups}\label{sec:B}

We treat the alternating groups, the groups of Lie type in defining characteristic and the classical groups in cross characteristic.
Throughout Appendices~\ref{sec:B} and~\ref{sec:C}, $Q=\ell^f$ denotes the field parameter of a group of Lie type and $p$ the characteristic of the representation.

For the exceptional isomorphisms in small degrees, the Schur multipliers and the outer automorphism groups, see
\href{https://www.math.colostate.edu/~hulpke/lectures/m601/ATLASClip.pdf\#page=6}{Tables~5 and~6 of the \emph{ATLAS}}.
Appendix~\ref{sec:D} treats the small groups together with their possible perfect triple covers.
For the remaining groups of Lie type we carry out the matrix calculations in the simply connected group.
Two lifts that differ pointwise by scalars coincide, since their ratio is a linear character of a perfect group.

\subsection{Alternating groups}\label{sec:B.1}

Let $N=A_m$.
Appendix~\ref{sec:D} covers $5\le m\le15$, including the triple covers of $A_6$ and $A_7$.
For $m\ge16$ the lift is $A_m$ itself and all automorphisms are induced by $S_m$.

As $g$ runs over the $3$-cycles, consider in $D_0$ the images of $g-g^{-1}$ and the differences between the matrices $g+g^{-1}$.
The two families are orthogonal under the trace pairing, since a single even permutation can invert any two $3$-cycles simultaneously.
If their supports meet in two letters, interchange those letters.
If they meet in one letter, interchange the other two letters in each support.
For equal supports use one transposition, and for disjoint supports use one in each.
Two spare letters allow us to adjust the parity if necessary.

Both $g-g^{-1}$ and $g+g^{-1}$ are nonscalar.
Indeed, put $g$ in a copy of $A_4$.
Some nontrivial weight of its normal Klein four-group occurs, and $g$ cycles the three nontrivial weights.
Thus $g\pm g^{-1}$ sends a nonzero vector of such a weight to a nonzero vector in the sum of the other two weight spaces.
Counting one dimension per three-letter support in each family, the bound for conjugate differences gives
\[
 n^2-1\le 2\binom m3. \tag{B.1}\label{eq:B.1}
\]

Take $s=\lfloor m/4\rfloor$ Klein four-groups on disjoint supports.
The $A_4$ on each block cycles its three nontrivial weights, and exchanging two whole blocks is an even permutation.
If a weight is nontrivial on $j\ge2$ blocks, then
\[
 n\ge 3^j\binom sj\ge\min\left\{9\binom s2,3^s\right\}
 >\sqrt{1+2\binom{4s+3}3}.
\]
The ratios of successive terms decrease, so the minimum occurs at an endpoint.
The last inequality holds for $s\ge4$.
This contradicts \eqref{eq:B.1}.
Consequently $(g-I)(h-I)=0$ for any two double transpositions $g,h$ with disjoint supports.

Choose a nonzero $(-1)$-eigenvector of $g$.
The alternating group on the letters outside its support fixes this vector, since the double transpositions on those letters generate that group.
Translating the vector by $A_m$ now gives vectors $v_{\mathbf a}$ indexed by ordered quadruples of distinct letters.

When a single entry $c$ is replaced by $e$, the difference of the two vectors is independent of the other entries.
Indeed, a double transposition moving $c$ to $e$ can be chosen to avoid the other entries.
The alternating group outside its support fixes the difference.
To compare two choices of the other entries, use the same two spare letters so that the double transposition avoids both sets of entries.
At least one position gives a nonzero difference, since otherwise all the vectors would coincide.
For that position write $z_{ce}$ for the old vector minus the new one.
Keeping the other entries fixed gives $z_{ce}+z_{ef}=z_{cf}$.

It follows that $e_c-e_e\mapsto z_{ce}$ defines a surjection from the augmentation submodule of the natural permutation module onto $V$.
Any submodule of the augmentation submodule containing a nonconstant vector is the whole augmentation submodule.
Indeed, subtract a suitable $3$-cycle translate to obtain a nonzero vector supported on at most three letters.
Taking another such difference on one nonzero coordinate and two zero coordinates gives a multiple of a coordinate difference.
Thus the unique nontrivial simple quotient is obtained by factoring out the constant vectors in the augmentation submodule.
The dot product makes this quotient self-dual, contrary to the choice of $V$.

\subsection{Groups of Lie type in defining characteristic}\label{sec:B.2}

Suppose $\ell=p$.
The exceptional derived groups at small parameters are covered by the alternating groups and by $U_3(3)$, $L_2(8)$ and $^2F_4(2)'$ in Appendix~\ref{sec:D}.
Any extra central kernel above the simply connected finite group is a $p$-group and acts trivially on a simple module.
Thus $V$ comes from a highest weight module for the simply connected algebraic group $\mathbf X$, by Steinberg's theorems as stated in \href{https://doi.org/10.1112/S1461157000000838}{L\"ubeck, \S1 and Theorems~2.2 and~2.3}.
In types where the longest Weyl group element acts as $-1$, every such module is self-dual.
This leaves types $A$, $D$ of odd rank and $E_6$, including their twisted forms.

Each nonzero digit in the $p$-adic expansion of the highest weight supplies a tensor factor.
By \href{https://doi.org/10.4153/CJM-1960-054-6}{Steinberg's automorphism theorem}, inner-diagonal automorphisms are realized by elements of the algebraic group, graph automorphisms permute the weight labels, and field automorphisms shift the digits cyclically.
Passing the last digit introduces the graph twist defining the finite group.
Uniqueness of the digit sequence and Schur's lemma show that each intertwiner agrees, up to a scalar, with a tensor product of intertwiners followed by a permutation of the factors.
Section~\ref{sec:4.4} therefore leaves just one nonzero digit.
Move it to position zero.
A field twist fixing that position makes a whole number of turns and so reduces to a graph automorphism.
The remaining inner-diagonal and graph automorphisms all come from automorphisms of the algebraic group.
Hence the full group preserves the image $\mathfrak d$ of the differential.

The Lie algebra $\mathfrak d$ is perfect and consists of traceless matrices.
Indeed, the source Lie algebra is generated by root vectors and their brackets, and each root vector is itself a bracket with the corresponding coroot, up to a nonzero factor.
Some simple coroot acts on the highest weight line by an integer between $1$ and $p-1$.
The image is therefore nonzero and, being perfect, cannot consist of scalars.

Modulo scalars, the image is one of the two summands of $D_0$.
Indeed, the source Lie algebra modulo its center is the simple module whose highest weight is the highest root.
Any noncentral ideal stable under the algebraic group contains a root space.
In a simply laced root system the Weyl group and brackets then give all root spaces and all simple coroots.
The center acts by scalars under the differential, and the highest root is $p$-restricted, so this simple module remains simple on restriction to the finite group.

\paragraph{The differential and the trilinear form.}
Put $K=L\cap kI$.
If the image of $\mathfrak d$ in $D_0$ is $U$, invariance of the trace pairing gives $[\mathfrak d,B]\subseteq B+K$.
The scalar component defines a map $U\otimes B\to K$, which vanishes since the two summands are self-dual and nonisomorphic.
If the image is $B$, we have $[B,B]\subseteq B+K$.
Its scalar component gives an invariant alternating form on $B$, whereas the invariant form, unique up to scalars, is symmetric.
In either case $\operatorname{ad}X$ preserves $B$ and $B^\perp$ for $X\in\mathfrak d$.
It also commutes with $J$, so by \eqref{eq:15} and \eqref{eq:16} it commutes with $\Phi$.

Thus, with $\varepsilon^2=0$, the transformation $I+\varepsilon X$ preserves the rearranged operator in \eqref{eq:13}.
Its dual action preserves the image of the transpose, the space of all $T(x,-,-)$.
Write $d_XT$ for the sum of the three terms obtained by applying $X$ in one slot at a time.
For fixed $x$, the sum of the last two terms lies in this image, as does the first term.
Hence there is a $Y$ such that $(d_XT)(x,y,z)=T(Yx,y,z)$.
Alternation allows us to move $Y$ between all three slots, so the lemma on direct sums of forms makes $Y$ a scalar.
A perfect Lie algebra acts trivially on a line, whence $d_XT=0$.

Contraction with $S$ gives $dX+2\Phi(X)=0$.
Taking $X\ne0$ and using $\operatorname{tr}X=0$ in \eqref{eq:5} gives $d^2=4$.
Change the sign of the second product if necessary to make $d=2$.
Then $\mathfrak d\subseteq\ker(\Phi+1)$ and its image modulo scalars fills the corresponding summand.
If $K\ne0$, the equality $n+1=4$ forces $p=3$, in which case $d_IT=3T=0$.
Consequently
\[
 d_XT=0\quad\text{for all }X\in\ker(\Phi+1).
 \tag{B.2}\label{eq:B.2}
\]

Write $m(x,y)=T(x,y,-)$.
If $f(x)=0$, then $X=(\Phi-1)(x\otimes f)$ satisfies \eqref{eq:B.2}.
Evaluate at $(x,y,z)$.
All terms involving $x\otimes f$ vanish, and $\Phi(x\otimes f)x=0$.
The two remaining terms are equal, giving $2S(f,m(x,y),m(x,z))=0$.
Thus, for fixed $y,z$,
\[
 F(x)=S(m(x,y),m(x,z),-)=x\,\lambda(x).
\]
Here $\lambda$ is a linear form, since $F$ is homogeneous of degree two and $x_iF_j=x_jF_i$.
Taking the divergence with respect to $x$ and using \eqref{eq:7} gives
\[
 \begin{aligned}
 (n+1)\lambda(x)
 &=\sum_i\big[S(m(e_i,y),m(x,z),e^i)
             +S(m(x,y),m(e_i,z),e^i)\big]\\
 &=2d\,T(x,y,z).
 \end{aligned}
\]
The two sums are $-dT(x,z,y)$ and $dT(x,y,z)$, respectively.
Since $n+1=2d=4$, we obtain $\lambda(x)=T(x,y,z)$.
Polarization gives
\[
 \begin{aligned}
 -2S(m(x,y),m(z,w),-)
 &=xT(y,z,w)-yT(x,z,w)\\
 &\quad-zT(x,y,w)+wT(x,y,z).
 \end{aligned}
\]
Indeed, the difference of the two sides vanishes when $z=x$ and is alternating within each pair, so it is fully alternating.
Yet it changes sign on exchanging the two pairs, and hence vanishes.
If $\sum_i x_i\wedge y_i\in\ker m$, summing the identity shows that the contraction of this bivector with every $m(z,w)$ is zero.
Since $m$ is surjective, the bivector is zero.
This contradicts $\binom n2>n$.

\subsection{Linear groups in cross characteristic}\label{sec:B.3}

From now on $\ell\ne p$.
First let $N=\mathrm{PSL}_2(Q)$.
The cases $Q=4,5,9$ belong to the alternating groups.
In the remaining cases the orbit lengths of the diagonal group on the nonzero weights of the upper unitriangular group, together with \eqref{eq:18}, give
\[
 n\ge (Q-1)/\gcd(2,Q-1),\qquad
 (n^2-2)^2\le 2fQ(Q^2-1). \tag{B.3}\label{eq:B.3}
\]
For $Q\ge9$ we have $n^2-2\ge Q^2/6$, so $2^f\le Q<72f$ and hence $f\le9$.
Substituting $n=\max\{5,(Q-1)/\gcd(2,Q-1)\}$ in the second inequality of \eqref{eq:B.3} and including $Q=7,8$ gives the parameters treated in Appendix~\ref{sec:D},
\[
 Q=7,8,11,13,17,19,23,25,27,29,31,49,81.
\]

Now let $N=\mathrm{PSL}_m(Q)$ with $m\ge3$.
Appendix~\ref{sec:D} covers $L_4(2)\cong A_8$ and $L_3(2)$, $L_3(3)$, $L_3(4)$, $L_4(3)$, $L_5(2)$ and $L_6(2)$.
All remaining lifts come from $\mathrm{SL}_m(Q)$.
The nonidentity transvections $t=I+x\alpha$ form a single automorphism-invariant class $C$.
The transvections with a fixed image line $l=\operatorname{im}(t-I)$, together with the identity, form a group $U_l$.
The point stabilizer acts transitively on its nonzero weights.

\paragraph{The case $Q>2$.}
Every root group is a line in some $U_l$, so all its additive weights occur, including the zero weight.
The point--hyperplane flags corresponding to any two root groups can be made coordinate flags in a common basis.
The diagonal torus then induces all scalings on each root group.
With $v=(Q^m-1)/(Q-1)$, the root group count gives $n^2-1\le |C|=v(Q^{m-1}-1)$.
But the \href{https://doi.org/10.1112/S0024611599001720}{minimum degree bound of Guralnick and Tiep} gives $n\ge v-2$, and
\[
 (v-2)^2-1-|C|=v(v-Q^{m-1}-3)+3>0.
\]

\paragraph{The case $Q=2$.}
Write the natural space as $X\oplus Y$, where $\dim X=3$ and $\dim Y=s=m-3\ge4$.
Take the additive group $A=\operatorname{Hom}(Y,X)$ in the upper right block and label its weights by $Y\otimes X^\vee$.
An element $H\in A$ centralizes $t$ if $Hx_Y=0$ and $\alpha_XH=0$.
Thus all weights of $kC$ have the form $x_Y\otimes c+b\otimes\alpha_X$ and have rank at most two.
The two general linear groups act transitively on weights of a given rank.
By the three-row matrix example following the missing-weight lemma, the only nonzero $A$-weights of $V$ have rank one.
Write $h$ for their common multiplicity.

Fix $0\ne e\in X$.
The intersection of $U_{\langle e\rangle}$ with $A$ is $R=e\otimes Y^\vee$.
Every nonzero $R$-weight $b\in Y$ extends to four rank-one $A$-weights $b\otimes c$, since $c(e)=1$.
It also extends to four weights of $U_{\langle e\rangle}$, so the nonzero weights of this group also have multiplicity $h$.
But
\[
 n\ge 7(2^s-1)h>(2^{s+2}-1)h.
\]
Hence $U_{\langle e\rangle}$ has a nonzero fixed vector.
Its averaging projection is nonscalar, and its conjugates are indexed by points and hyperplanes.
The stabilizer conditions for a point and a hyperplane are $Hx_Y=0$ and $\alpha_XH=0$, respectively, so all weights of the permutation module have rank at most one.
Take two rank-one weights with independent row factors and independent column factors.
Their sum and difference both have rank two.
The missing-weight lemma now gives an injection from a nonzero space into the zero space, a contradiction.

\subsection{Unitary groups in cross characteristic}\label{sec:B.4}

Let $N=\mathrm{PSU}_m(Q)$ with $m\ge3$.
Omit the nonsimple group $U_3(2)$ and the groups $U_3(3)$, $U_3(4)$, $U_3(8)$, $U_4(2)$, $U_4(3)$ and $U_5(2)$ treated in Appendix~\ref{sec:D}.
The remaining lifts come from $\mathrm{SU}_m(Q)$.
Automorphisms act on root group parameters by scalings and field automorphisms.
Each isotropic line $l=\langle x\rangle$ gives a root group $Z_l$.
For a fixed nonzero scalar $\theta$ of trace zero, write
\[
 t_l(a)y=y+\theta a\langle y,x\rangle x,\qquad a\in\mathbb F_Q.
\]

On two distinct lines we can simultaneously scale the parameters by $\lambda$ and $\lambda^{-1}$.
For nonorthogonal lines use $b,\bar b^{-1}$ on a hyperbolic pair and adjust the determinant on the orthogonal complement.
For orthogonal lines use $b,b^{-1}$ on the totally isotropic plane and the inverse adjoint on the dual plane.
Here $b\bar b=\lambda$ runs through $\mathbb F_Q^\times$.
On the same line both parameters scale by $\lambda$.

The unipotent radical of the line stabilizer has center $Z_l$ and consists of the matrices
\[
 \begin{pmatrix}1&-b^*&c\\0&I&b\\0&0&1\end{pmatrix},
 \qquad c+\bar c=-b^*b.
\]
Scaling shows that every nontrivial central weight occurs.
For each such weight the commutator pairing is nondegenerate, since for $b\ne0$ the quantity $b'^*b-b^*b'$ runs through the scalars of trace zero.
In the symplectic space obtained by factoring out the center, take two complementary maximal totally isotropic subspaces.
The preimage of the first has a common eigenvector, whose translates under the preimage of the second have $Q^{m-2}$ distinct weights.
Hence $n\ge (Q-1)Q^{m-2}$.

\paragraph{Dimension three.}
Suppose $m=3$, so $Q\ge5$.
Differences of root elements with nonzero parameters in the same root group span a nonzero submodule of $D_0$.
Indeed, if $\sum_{a\ne0}c_a t_l(a)$ is scalar, the additive Fourier transform of the coefficients is constant on all nontrivial additive weights.
Fourier inversion then makes $c_a$ constant for $a\ne0$.
There are $Q^3+1$ isotropic points, so the submodule has dimension at most
$(Q-2)(Q^3+1)<(Q-1)^2Q^2-2$.
It must therefore be simple and nondegenerate for the trace pairing.

For each nontrivial multiplicative character $\chi$ take $c_a=\chi(a)$.
The resulting sums lie in the space of differences.
Simultaneous scaling shows that two such sums can pair nontrivially only if their characters are equal or inverse.
If $p\mid Q-1$, all these pairings vanish, since each orbit of parameter pairs has length $Q-1$, which is zero in $k$.
The sums would span a totally isotropic submodule, yet each is nonscalar.
Thus there can be no such $\chi$, forcing $Q-1$ to be a power of $p$.
In that case take a nonzero homomorphism $c\colon\mathbb F_Q^\times\to(k,+)$.
Since $Q-1>3$, we have $\sum_{a\ne0}c_a^j=0$ for $j=0,1,2$.
Scalings and field automorphisms replace the coefficients by affine linear functions of $c_a$.
The coefficients in the pairing still sum to zero on each orbit under simultaneous scaling, again giving a nonzero totally isotropic submodule.

Thus $p\nmid Q-1$.
Grouping the characters into orbits under $\chi\mapsto\chi^\ell$ and $\chi\mapsto\chi^{-1}$ gives pairwise orthogonal nonzero submodules.
The space of differences is simple, so there is only one orbit and $Q-2\le2f$.
The only solution with $Q\ge5$ is $Q=8$, already in Appendix~\ref{sec:D}.

\paragraph{Dimension at least four.}
Write $m=2s+\delta$ with $\delta=0,1$.
In the stabilizer of a maximal totally isotropic subspace, use blocks of sizes $(s,\delta,s)$ and take the additive group of skew-Hermitian matrices in the upper right block.
Multiplying by a nonzero scalar of trace zero and using the matrix and field traces to pair matrices, we label its weights by Hermitian matrices.
The general linear group is transitive on matrices of each rank.
The determinant condition for the special unitary group can be met by adjusting the action on the radical or on the middle line.
For full rank in even dimension the available determinant factors are generated by $\mathbb F_Q^\times$ and the elements of norm one.
Thus an orbit splits into at most two orbits, and splitting is possible only for odd $Q$.

Every nonzero weight has multiplicity at least $Q^\delta$.
In odd dimension diagonalize the weight with a nonzero entry in the first position.
The unitriangular group of the three-dimensional unitary space on the corresponding hyperbolic pair and the middle line centralizes the upper right block group.
Its central weight is nontrivial, so the commutator calculation above applies.

If $Q>2$, every Hermitian form here has a nonzero isotropic vector, by surjectivity of the norm or by taking a vector in the radical.
Thus the root groups have nonzero fixed vectors.
The root group count and the number of isotropic lines give
\[
 n^2-1\le (Q-1)\frac{(Q^m-(-1)^m)(Q^{m-1}+(-1)^m)}{Q^2-1},
 \qquad n\le Q^{m-1}.
\]
If $s=2$ then $Q>2$.
The full rank-two orbit has length
$|\mathrm{GL}_2(Q^2)|/|\mathrm{GU}_2(Q)|=Q(Q-1)(Q^2+1)$.
Multiplying by $Q^\delta$ gives more than $Q^{m-1}$.
For $m=4$ and $Q\ge5$ even half the orbit exceeds this bound.

Now let $s\ge3$ and $Q\ge2$.
If the direction vector of a transvection has last block $z$, every upper right block $H$ satisfying $Hz=0$ centralizes that transvection.
The annihilator is supported on one row and one column in suitable coordinates, so weights of the permutation module on transvections have rank at most two.
For $r\ge3$ take in an $r\times r$ block the matrices
\[
 M(a)_{ij}=\operatorname{Tr}_{\mathbb F_{Q^r}/\mathbb F_Q}(a e_i e_j),
 \qquad a\in\mathbb F_{Q^r}, \tag{B.4}\label{eq:B.4}
\]
where the $e_i$ form a basis of the field extension.
Every nonzero difference has full rank.

If $Q>2$, the weight multiplicity bound from the root group count shows that every weight of $\mathcal M$ also has rank at most two.
Yet every rank-$r$ orbit contains two matrices whose difference has rank $r$.
Indeed, the full orbit contains the $Q^r-1$ nonzero $M(a)$.
If the full-rank orbit splits, first take two of these in the same half, then move both to the desired half by a single general linear transformation.
The subgroup defined by the determinant condition is normal, so the general linear group permutes the halves.
If $Q=2$, weights of a given rank have equal multiplicity.
Take two disjoint pairs of nonzero field elements with the same sum.
The missing-weight lemma again rules out rank $r$.
Finally, $\operatorname{diag}(1,1,0)$ and $E_{13}+E_{31}$ have sum and difference of rank three, excluding rank two as well.

The rank-one orbit has length $R=(Q^{2s}-1)/(Q+1)$, below the bound in
\href{https://api.repository.cam.ac.uk/server/api/core/bitstreams/363e6464-49fa-4e7a-a80c-d34d2ca62da4/content\#page=5}{Guralnick--Magaard--Saxl--Tiep, Theorem~2.6}.
Indeed, the ratio of that bound to $R$ is $(Q^{2s-1}-Q)/(Q^2-1)$, with an additional divisor $\gcd(2,Q-1)$ in dimension four, and is always greater than one.
Thus $V$ is a Weil module and $n\le Q^\delta R+1$.
The rank-one weights have multiplicity exactly $Q^\delta$, and the zero weight space has dimension at most one.
Group the weights into blocks according to their image lines.
Weights from different blocks add to a matrix of rank two, so the block lemma gives
\[
 2\frac{Q^{2s}-1}{Q^2-1}\le Q^{1+\delta}.
\]
The left side is at least $2(Q^2+1)$, which exceeds the right side.

\subsection{Symplectic groups in cross characteristic}\label{sec:B.5}

Let $N=\mathrm{PSp}_{2m}(Q)$ with $m\ge2$.
These groups have no perfect triple covers.
By the \href{https://doi.org/10.1515/jgth.2005.8.3.291}{real class theorem of Tiep and Zalesski}, if $Q\not\equiv3\pmod4$, every element is conjugate to its inverse, so all simple modules are self-dual.
Appendix~\ref{sec:D} covers $S_4(3)\cong U_4(2)$ and $S_6(3)$.
The remaining cases have $Q\equiv3\pmod4$.

\paragraph{The case $Q\ge7$.}
The nontrivial additive weights of a long root group form two orbits according to square class.
If only one orbit occurs, then $V$ is a Weil module by
\href{https://api.repository.cam.ac.uk/server/api/core/bitstreams/363e6464-49fa-4e7a-a80c-d34d2ca62da4/content\#page=4}{Guralnick--Magaard--Saxl--Tiep, Theorem~2.2}.
If both occur, group the nonzero parameters on each line by square class.
Take the differences within each class as one family and the sums over each class as the other.
Any two distinct lines can be chosen as directions in a common hyperbolic basis.
We can therefore preserve both lines and scale the parameters on either one by any square.
It follows that the two families are orthogonal under the trace pairing.
Both contain nonscalar matrices, since by Fourier inversion as in Section~\ref{sec:B.4} a scalar combination must have constant coefficients on the nonzero parameters.
Taking conjugate differences of the sums and counting all nonidentity transvections gives
\[
 n^2-1\le Q^{2m}-1,\qquad
 n\le Q^m<\frac{(Q^m-1)(Q^m-Q)}{2(Q+1)}.
\]
Theorem~2.1 of the same paper again gives a Weil module.
By Theorem~2.2 only one orbit of nontrivial weights occurs on a long root group in a Weil module.
Hence the nonzero weights of the additive group of symmetric matrices in the upper right block are all symmetric matrices of rank one.
Otherwise the nondegenerate part of such a form would represent every nonzero field element, giving both orbits on a long root group.

\paragraph{The case $Q=3$.}
Here $m\ge4$.
As in Section~\ref{sec:B.4}, the permutation module on transvections has only weights of rank at most two on the upper right symmetric matrix group.
For $r\ge3$ use the symmetric matrices in \eqref{eq:B.4}.
Since $\det M(a)/\det M(1)=\operatorname{Norm}(a)$, we can prescribe either discriminant class.
Take distinct nonzero squares $u,v$ in $\mathbb F_{3^r}$ with $u+v=-1$.
Then $M(au),M(av),M(a)$ lie in the same orbit, the first two have difference of full rank, and their sum is the negative of the third.

There are at least two such unordered pairs.
Indeed, $x^2+y^2=-1$ has $3^r\pm1$ solutions, by factoring in the split case or counting fibers of the norm from a quadratic extension.
Discard at most four solutions with a zero coordinate, divide the count by four and discard at most one pair with $u=v$.
At least four ordered pairs remain.
The missing-weight lemma now excludes rank $r$.
Two rank-two matrices of the same type on disjoint two-dimensional blocks have sum and difference of rank four, excluding rank two as well.

Each orbit of nonzero weights has length $(Q^m-1)/2$, less than $(Q^m-1)(Q^m-Q)/(2(Q+1))$.
By \href{https://api.repository.cam.ac.uk/server/api/core/bitstreams/363e6464-49fa-4e7a-a80c-d34d2ca62da4/content\#page=5}{condition (Q) of Theorem~2.3 in the same paper}, we again obtain a Weil module.

In both cases $n\le(Q^m+1)/2$.
Thus just one rank-one orbit occurs, with multiplicity one, and the zero weight space has dimension at most one.
Weights with different image lines have sum of rank two, and each line accounts for $(Q-1)/2$ weights.
The block lemma gives $2(Q^m-1)/(Q-1)\le (Q+1)/2$, a contradiction.

\subsection{Orthogonal groups in cross characteristic}\label{sec:B.6}

Let $F$ be the natural orthogonal space of dimension $r+2$, with quadratic form $Q_F$ and polar form $(\ ,\ )$.
The low-dimensional isomorphisms and $\Omega_{2j+1}(Q)\cong\mathrm{Sp}_{2j}(Q)$ for even $Q$ allow us to take $r\ge5$.
Appendix~\ref{sec:D} covers $\Omega_7(3)$, its triple cover and $O_{10}^\pm(2)$.
The remaining groups have no perfect triple cover, so $\widetilde N=N$.
If all classes were real, $V$ and $V^\vee$ would have the same Brauer character.
Thus by Taylor and Vinroot~\cite[Theorem~3.1]{TV} the only case left in dimension $4m$ is $\mathrm{P}\Omega^+_{4m}(Q)$ with $m\ge3$ and $Q\equiv3\pmod4$.
With dimension eight excluded, automorphisms preserve singular points and totally singular planes separately.

Choose a hyperbolic pair $x,x'$ with orthogonal complement $F_0$.
The unipotent radical $U_x$ of the stabilizer of $\langle x\rangle$ is parametrized by the additive group of $x^\perp/\langle x\rangle$, which we identify with $F_0$.
Its element $u_x(w)$ fixes $x$, sends $x'$ to $x'+w-Q_F(w)x$ and sends $v\in F_0$ to $v-(w,v)x$.
For singular $w$ write $t_{x,w}=u_x(w)$.
When $w\ne0$ this is a long root element, labeled by the nonzero exterior product $x\wedge w$ on a totally singular plane.
Fix a nontrivial additive character $\psi$ and write the weights of $U_x$ as $w\mapsto\psi((a,w))$, with weight spaces $E_{x,a}$.

We first determine the weights of $U_x$ and the action of their stabilizers.
We shall then compare the traces of two conjugate transvections on a totally singular three-space.

\begin{enumerate}\setlength{\itemsep}{3pt}
\item The group $U_x$ has no nonzero fixed vector.
The labels that occur are either all singular or all nonsingular.
\item For every label $a$ that occurs, if $0\ne y\in F_0\cap a^\perp$ is singular and $w\in F_0\cap\langle y,a\rangle^\perp$, then $u_y(w)$ acts trivially on $E_{x,a}$.
\end{enumerate}

\paragraph{The case $Q>2$.}
Let $s_j$ count the nonzero singular vectors in the $j$ dimensions left after removing hyperbolic pairs.
For these vectors and the set $C$ of long root elements we find
\[
 s_j=Q^{j-1}-1+\eta(Q-1)Q^{j/2-1},\qquad
 |C|=\frac{s_{r+2}s_r}{Q^2-1},
\]
where $\eta=0$ in odd dimension and $\eta=\pm1$ according to the type in even dimension.
The second formula counts points and totally singular planes through a point.
For $\mathrm{P}\Omega^+_{4m}(Q)$ above we have $r=4m-2\ge10$ and $\eta=+1$.

Every long root group has a nonzero fixed vector, since $a^\perp$ always contains a nonzero singular vector.
Any two totally singular planes can be made coordinate planes in a common Witt basis.
Choose bases adapted to their intersection and the rank of the pairing, then apply Witt's extension theorem.
Preserving both planes, we may scale the parameter of the first long root group arbitrarily and correct the spinor norm on a third hyperbolic pair unused by the first plane.
The same argument works with a singular line in place of the second plane.
The root group count gives $n^2-1\le |C|$.

Put $u=Q^{r-1}$ and $b_\pm=1\pm Q^{-2}$.
The group $\Omega(F_0)$ is transitive on the nonzero vectors of each fixed norm.
For a nonzero norm the size of this set is $u\pm Q^{(r-1)/2}$ in odd dimension and $u-\eta Q^{r/2-1}$ in even dimension.
Thus every such set, including the nonzero singular vectors, has size in $[b_-u,b_+u]$, and $s_{r+2}\le b_+Q^2u$.
It follows that
\[
 b_-u\le n\le\sqrt{1+|C|}<4u/3.
\]
Only one norm can occur among the nonzero weights, each with multiplicity one.
If the zero weight occurs, the averaging projections for the groups $U_x$ are nonscalar.
Their differences are orthogonal to differences of long root elements with nonzero parameters in the same root group.
Counting points and parameter differences gives
\[
 n^2-1\le \frac{s_{r+2}+(Q-2)|C|}{Q-1}.
\]
This contradicts the lower bound.
Indeed, after division by $u^2$ the right side is bounded above by
\[
 \frac{Q^{-2} b_++(Q-2)b_+^2/b_-}{Q-1}<b_-^2-\frac1{u^2}.
\]
Subtracting the left side from $b_-^2$ gives a fraction with denominator $Q^4(Q-1)^2(Q+1)$ and numerator $Q^4(Q-2)(Q-3)+2Q^3-Q^2-Q+2$, and $u\ge Q^4$.

This proves the first assertion.
For the second, $u_y(w)$ belongs to the stabilizer of $a$ in $\Omega(F_0)$.
The weight space is one-dimensional, so a perfect stabilizer acts trivially on it.
For singular $a$ the stabilizer is an extension of $\Omega_{r-2}(Q)$ by the additive group of its natural module.
The quotient is perfect and the natural module has no trivial quotient, the smallest case being $r=5$ with $Q\ge5$.
For nonsingular $a$ the scalings of $x$ in the point stabilizer make the norm run through a square class.
A single norm is therefore possible only for $Q=3$.
Then $r\ge7$ and the stabilizer is the perfect group $\Omega_{r-1}(3)$.

\paragraph{The case $Q=2$.}
Here $r+2\ge14$.
Choose a maximal totally singular space $L_0$, of dimension at least six.
The weights of the additive group $\Lambda^2 L_0$ in the upper right block are alternating forms, and $\mathrm{GL}(L_0)$ is transitive on forms of each rank.
The permutation module on long root elements has only weights of rank at most four.
Indeed, every alternating matrix killing the last blocks of two basis vectors of the plane fixes the corresponding root element, so its stabilizer has annihilator supported on two rows and two columns.
Similarly the point permutation module has only weights of rank at most two.

For $2j\ge6$, take the multiplication matrices $A$ of $\mathbb F_{2^j}$ and form the alternating block matrices
$\left(\begin{smallmatrix}0&A\\A^{\mathsf T}&0\end{smallmatrix}\right)$.
All nonzero differences have rank $2j$.
Taking two disjoint pairs of nonzero field elements with the same sum, the missing-weight lemma excludes rank $2j$.
Write $ij=E_{ij}+E_{ji}$.
The forms $12+34$ and $23+56$ have sum and difference of rank six, excluding rank four.
If there were a nonscalar equivariant family of matrices indexed by points, the forms $12,34$ would likewise exclude rank two, which is impossible.

The averaging projection for $U_x$ must therefore be zero, and the sum of $u_x(w)$ over nonzero singular parameters is scalar.
On the weight $a\ne0$ this sum acts as
$-1+\eta 2^{r/2-1}(-1)^{Q_F(a)}$.
This follows by selecting singular vectors with $(1+(-1)^{Q_F(w)})/2$ and translating $w\mapsto w+a$.
The two values are distinct, proving the first assertion.

For the second assertion, first suppose $y,w$ span a totally singular plane.
If $a\notin\langle y,w\rangle$, choose a singular vector $v$ perpendicular to the plane with $(a,v)=1$.
This is possible since the orthogonal complement of the plane modulo the plane is spanned by singular vectors.
Extend $x,v,y,w$ to a basis of a maximal totally singular space.
If $t_{y,w}$ had a $(-1)$-eigenvector in $E_{x,a}$, a corresponding alternating weight would have entries one at $xv,yw$ and zero at $xy,xw$.
Its rank would be at least four, a contradiction.

If $a$ lies in the plane, choose a basis $a,w$ of it and an independent singular vector $v$ perpendicular to both.
Use $t_{a,w}=t_{v,w}t_{a+v,w}$.
For general $w$, the available singular vectors span $F_0\cap\langle y,a\rangle^\perp$.
Indeed, this space contains a hyperbolic pair, and any vector orthogonal to the pair becomes singular after adding a suitable vector in its span.

\paragraph{Excluding nonsingular labels.}
For mutually orthogonal singular vectors $x,y$ and vectors $v,w$ perpendicular to both, direct multiplication gives
\[
 \begin{aligned}
 [u_x(v),u_y(w)]&=t_{x,(v,w)y},\\
 u_{y+cx}(w)&=u_y(w)u_x(cw)t_{x,cQ_F(w)y}.
 \end{aligned}\tag{B.5}\label{eq:B.5}
\]
Choose a hyperbolic pair $y,y'$ in $F_0\cap a^\perp$ and let $F_1$ be its orthogonal complement in $F_0$.
The space $E_{x,a}$ is fixed pointwise by $t_{x,cy}$ for all $c$ and, by the second assertion, by $u_y(w)$ for $w\in F_1\cap a^\perp$.
On the fixed space of this root group, $u_x(F_1)$ and $u_y(F_1)$ commute.
Decompose a nonzero vector of $E_{x,a}$ into simultaneous weight vectors and take a nonzero component.
Its two weights on $F_1$ are $a$ and $\lambda a$ for some $\lambda$.
Put $b=y-\lambda x$.
By the second identity in \eqref{eq:B.5}, this component is fixed by every $u_b(w)$ with $w\in F_1$, and also by every $t_{b,cx}$.
Its $U_b$-weight labels in $b^\perp/\langle b\rangle$ must therefore lie on the singular line spanned by $x$, contradicting the first assertion.

\paragraph{Excluding singular labels.}
Take a totally singular three-space $P=\langle x\rangle\oplus P_0$ with $P_0\subset F_0$.
Let $R_P$ be generated by all $u_y(w)$ with $0\ne y\in P$ and $w\in P^\perp$.
Its fixed space is
\[
 V^{R_P}=\bigoplus_{0\ne a\in P_0} E_{x,a}.
\]
The inclusion from left to right follows by considering the elements of $U_x$ with parameters in $P^\perp$.
Conversely, split off the $x$-component of $w$ and apply the second assertion to the remaining basis directions of $P$.
The second identity in \eqref{eq:B.5} then extends invariance in the basis directions to invariance under all of $R_P$.

By transitivity of $\Omega(F_0)$ on nonzero singular labels, the summands on the right all have the same dimension $e>0$.
The group $\mathrm{SL}_3(Q)$ acting naturally on $P$ and by inverse transposes on its dual normalizes $R_P$.
On this fixed space a nonidentity transvection in its first-row subgroup has Brauer character value $-e$, since each nonzero weight of the two-dimensional additive group occurs $e$ times.

A transvection in the lower right $\mathrm{SL}_2(Q)$ fixes $Q-1$ nonzero labels and acts trivially on the corresponding summands.
Indeed, it has the form $t_{y,w}$ with $y$ on the fixed line and $w$ in the dual direction annihilating that line, so the second assertion applies.
The other orbits contribute zero, giving Brauer character value $(Q-1)e$.
The two transvections are conjugate, a contradiction.

\section{Exceptional groups in cross characteristic}\label{sec:C}

We continue to assume that $\ell\ne p$. In small rank we can compare lower bounds on irreducible degrees directly with \eqref{eq:18}. In higher rank we use root groups and permutation modules on geometric point sets to bound the dimensions of the two simple summands of $D_0$ separately. For the root group relations and the Bruhat decomposition, see
Steinberg~\cite{Lectures}.

\subsection{Degree bounds and real classes}\label{sec:C.1}

Every element of \({}^3D_4(Q)\) is conjugate to its inverse by
\href{https://arxiv.org/pdf/1006.3377\#page=2}{Vdovin and Gal't, Theorem~1}.
There is no triple cover, so each simple module has the same Brauer character as its dual. This contradicts the non-self-duality of $V$.

For $\operatorname{Sz}(Q)$ and \({}^2G_2(Q)\) we use the Landazuri--Seitz bounds $(Q-1)\sqrt{Q/2}$ and $Q(Q-1)$, respectively, as given in
\href{https://www.math.univ-paris13.fr/~bobol/indp2.pdf\#page=55}{Craven, Oliver and Semeraro, Table~11.1}.
They give
\[
 \begin{aligned}
 (n^2-2)^2&>(0.48Q^3)^2>2fQ^5 &&\text{for }\operatorname{Sz}(Q),\quad Q\ge128,\\
 (n^2-2)^2&>(0.9Q^4)^2>2fQ^7 &&\text{for }{}^2G_2(Q),\quad Q\ge27.
 \end{aligned}
 \tag{C.1}\label{eq:C.1}
\]
The last inequality in each line holds at the stated threshold, and $Q/f$ increases thereafter. The last term in each line bounds twice the order of the corresponding automorphism group from above. Thus \eqref{eq:C.1} contradicts \eqref{eq:18}.

The isomorphisms $G_2(2)'\cong\operatorname{PSU}_3(3)$ and \({}^2G_2(3)'\cong\operatorname{PSL}_2(8)\) place these two groups among the classical groups. Appendix~\ref{sec:D} treats the following small cases and their permitted central covers.
\[
 \operatorname{Sz}(8),\quad\operatorname{Sz}(32),\quad
 G_2(3),\quad G_2(4),\quad F_4(2),\quad
 E_6(2),\quad{}^2E_6(2),\quad{}^2F_4(2)'.
\]
Section~\ref{sec:C.6} treats the large Ree groups \({}^2F_4(Q)\) for $Q\ge8$.

\subsection{Dimension bounds from root elements}\label{sec:C.2}

First suppose that $Q>2$ and consider the six families in the table below. Write $[a]=Q^a-1$ and $[-a]=Q^a+1$ for $a>0$. Let $Z$ be the highest long root group and $R$ the unipotent radical of its normalizer. In the table, $|R|=Q^{1+2j}$ and $C_0$ counts the long root elements. The grading by the coroot of the highest root gives the type of the derived subgroup of the Levi factor and the value of $j$. The last column is the index of the parabolic multiplied by $Q-1$.

\begin{center}
\setlength{\tabcolsep}{1.62em}
\begin{tabular}{cccc}
\toprule
$N$ & Derived Levi subgroup & $j$ & $C_0$ \\
\midrule
$G_2$ & $A_1$ & 2 & $[6]$ \\
$F_4$ & $C_3$ & 7 & $[8][12]/[4]$ \\
$E_6$ & $A_5$ & 10 & $[8][9][12]/([3][4])$ \\
\({}^2E_6\) & \({}^2A_5\) & 10 & $[8][-9][12]/([-3][4])$ \\
$E_7$ & $D_6$ & 16 & $[12][14][18]/([4][6])$ \\
$E_8$ & $E_7$ & 28 & $[20][24][30]/([6][10])$ \\
\bottomrule
\end{tabular}
\end{center}

Take all long root groups. If $\Gamma$ contains an exceptional graph automorphism interchanging long and short roots, include their short root images as well. Let $C$ be the set of all nonidentity elements in the chosen groups. In a perfect cover we take the standard root elements. For \({}^2E_6\) the long roots come from absolute roots fixed by the graph automorphism.

The long roots contain a subsystem of type $A_2$. On the two-dimensional additive group in its first row, $\mathrm{SL}_2(Q)$ permutes the nonzero weights transitively. Thus every weight, including the zero weight, occurs on restriction to any line. In the twisted case we work inside the fixed $F_4$. Any two of the chosen root groups are normalized by a common split torus. Indeed, the standard Borel subgroup normalizes the highest root group, and the exceptional graph automorphism has a representative preserving this Borel subgroup, so the assertion follows from the Bruhat decomposition. On each root group the torus induces all scalar multiplications, as one sees by taking the coroot of an adjacent root.

By the root group counting lemma, the conjugate differences of the averaging projections and the differences between elements with nonzero parameters in a single root group span the two simple modules $A$ and $D$ in $D_0$, respectively. In particular,
\[
 p\nmid Q-1,\qquad n^2-1\le |C|. \tag{C.2}\label{eq:C.2}
\]

Multiplicative characters give a further bound on $\dim D$. Let $v$ be the number of root groups. For each root group $X$ take a nontrivial multiplicative character $\chi$ and form the matrix
\[
 Y_{\chi,X}=\sum_{a\ne0}\chi(a)t_X(a).
\]
This is a linear combination of parameter differences. Since all additive weights occur, the group algebra of $X$ acts faithfully on $V$, so $Y_{\chi,X}$ is nonscalar. If the point stabilizer acts on the parameters by maps of the form $a\mapsto ca^{\ell^i}$, the conjugates of one such matrix span at most $f$ dimensions on each root group. Their images span $D$, giving
\[
 \dim D\le fv,\qquad n^2-1\le(f+1)v . \tag{C.3}\label{eq:C.3}
\]
The condition holds whenever the point stabilizer normalizes the full group of scalar multiplications on the parameters. Indeed, dividing such an additive automorphism by its value at $1$ gives a multiplicative map and hence a field automorphism.

For $F_4(Q)$ with $Q\ge4$ even, Landazuri and Seitz~\cite[Lemma~4.8(a)]{LS} give
\[
 n\ge \tfrac12 Q^7(Q^3-1)(Q-1)\ge 2Q^8.
\]
Even counting both root lengths, $|C|\le 2(Q^4+1)(Q^{12}-1)<4Q^{16}-1\le n^2-1$, contrary to \eqref{eq:C.2}.

For $G_2$ with $Q\ge8$ even we have $n\ge Q(Q^2-1)$. The root group normalizer induces scalar multiplications, and the outer automorphisms add only field automorphisms. Thus \eqref{eq:C.3} gives
\[
 n^2-1\le (f+1)(Q^6-1)/(Q-1)
 \le 4(Q^6-1)/7,
\]
contradicting $n\ge Q(Q^2-1)$.

For odd $Q\ge5$ we can compare two families of matrices in $D$ for all six types. For $t,s$ in the same root group with $t\ne1$ and $s\notin\{1,t,t^{-1}\}$, take
\[
 t-t^{-1},\qquad (t+t^{-1})-(s+s^{-1}).
\]
Since all additive weights occur, both families contain nonscalar matrices and the images of each family span $D$. Choose one matrix from each family and place their root groups under a common torus. An element of the torus simultaneously negates the parameters of both root groups. Indeed, each root defines a nonzero functional on the coroot lattice modulo two, since it pairs oddly with some coroot. In the twisted case we can use coroots in the fixed $F_4$. Two nonzero functionals over $\mathbb F_2$ always take the value one simultaneously on some vector. Evaluate a corresponding cocharacter at $-1$. This negates the first matrix and fixes the second, so the two families are orthogonal, contradicting the nondegeneracy of the trace pairing on $D$.

\subsection{The two sides of the highest root}\label{sec:C.3}

Consider $F_4(3)$ and the four families of type $E$ over $\mathbb F_3$ or a field of even order. Throughout this subsection $Q>2$, so $|C|=C_0$. Let $\theta$ be the highest root. In the grading by $\theta^\vee$, the only root of degree two is $\theta$, and each root $\alpha$ of degree one pairs only with $\theta-\alpha$. The commutator constants are $\pm1$ in the simply laced systems and may also be $\pm2$ in $F_4$. All are nonzero. In the twisted case we make the same calculation over the quadratic extension, since descent preserves rank. Thus $Z=Z(R)$ and the commutator induces a nondegenerate symplectic pairing on $W=R/Z$.

On any nontrivial central weight space $V_a$, decompose with respect to the inverse image of a maximal totally isotropic subspace of $W$. Lifts of a complementary totally isotropic subspace induce all translations of the weights, so $\dim V_a$ is a positive multiple of $Q^j$. The torus permutes the nontrivial central weights transitively. In every row of the table,
\[
 C_0+1<4(Q-1)^2Q^{2j}.
\]
Indeed, after division by $Q^{2j+2}$ the left side is less than $3/2$ and the right side is at least $16/9$. By \eqref{eq:C.2} each nontrivial central weight space $V_a$ therefore has dimension exactly $Q^j$.

\paragraph{Type $E$ over $\mathbb F_3$.}
Let $\epsilon$ be the sign of $D$. Write $P_0$ for the averaging projection of $Z$ and take $1\ne g\in Z$. Since $A$ has the opposite sign, the conjugate differences of $\Phi(P_0)+\epsilon P_0$ are scalar. By perfectness and Schur's lemma, the matrix itself is scalar. Also, $\Phi(g-g^{-1})-\epsilon(g-g^{-1})$ is scalar and changes sign under conjugation inverting $g$, so it vanishes. Combining these facts with $3P_0=I+g+g^{-1}$ gives
\[
 \Phi(g)=-\epsilon(g^{-1}+I)+cI .
\]
Substitution in \eqref{eq:8} gives $c=0$. Hence for the projection $P_a$ onto a nontrivial central weight space,
\[
 \Phi(P_a)=-\epsilon P_{-a}+\frac{d+2\epsilon}{3}I . \tag{C.4}\label{eq:C.4}
\]

Take $h=\theta^\vee(-1)$. It acts as $-I$ on $W$. In the expansion of $\theta^\vee$ in simple coroots, the coefficient of $\alpha_0^\vee$ is two, where $\alpha_0$ is the unique simple root not orthogonal to $\theta$. Indeed, $\langle\theta,\theta^\vee\rangle=2$ and $\langle\theta,\alpha_0^\vee\rangle=1$. Thus $h$ is a product of values of the other simple coroots at $-1$ and belongs to the derived Levi subgroup. In the twisted case the paired factors descend together. This subgroup is perfect and preserves $V_a$, so $h$ has determinant one on $V_a$.

Choose complementary totally isotropic subspaces of $W$ and lift their vectors to elements inverted by $h$. The lifts of each vector differ by elements of $Z$, and exactly one lift is inverted by $h$ since squaring is bijective on $Z$. The chosen lifts of each totally isotropic subspace form a subgroup. Translate a nonzero fixed vector of the first subgroup by the second to obtain a basis $e_x$ indexed by $x\in\mathbb F_3^j$. These vectors have distinct weights under the first subgroup, so $h e_x=\pm e_{-x}$ with the same sign for all $x$. Each of $j=10,16,28$ is even, making $x\mapsto-x$ an even permutation. The determinant condition therefore gives the positive sign.

The weights of the first subgroup imply that $T(e_x,e_y,e_z)$ can be nonzero only when $x+y+z=0$. Applying $h$ and then translating all three indices by $2x$ sends such a triple to $(x,z,y)$, so alternation forces the value to vanish. Since $-2a=a$, it follows that $P_a\Phi(P_a)P_a=0$. Equation \eqref{eq:C.4} gives $d=-2\epsilon$, while taking traces gives $d\,3^j=-\epsilon\,3^j$, a contradiction.

\paragraph{Multiplicity of the top coordinate.}
Take a long root group $X$ of degree one, using a root fixed by the graph automorphism in the twisted case. It is conjugate to $Z$, and on each $V_a$ with $a\ne0$ all its weights have equal multiplicity by commutator translations. Thus each nonzero weight of $X$ has multiplicity
\[
 Q^j-(Q-1)Q^{j-1}=Q^{j-1} \tag{C.5}\label{eq:C.5}
\]
in $V^Z$. Use the symplectic pairing and the field trace to label the weights of $W$ by vectors, choosing the top coordinate to pair with $X$. By \eqref{eq:C.5} there are $Q^{j-1}$ weights in $V^Z$ with top coordinate one, counted with multiplicity. Section~\ref{sec:C.5} gives the corresponding count for $Q=2$.

\subsection{Elimination in four layers}\label{sec:C.4}

\paragraph{Type $E$ over fields of even order.}
We first work in the absolute root system, with roots of squared length two. Let $\alpha_0$ be the unique simple root not orthogonal to $\theta$ and take $\lambda=\theta-\alpha_0$ as the top root. The Dynkin diagram shows that $\alpha_0$ is an end node. Sort the roots $\alpha$ of degree one into layers according to $2-(\alpha,\lambda)$. The layer sizes are
\[
 1,\quad j-1,\quad j-1,\quad1 .
\]
Indeed, the top and bottom roots are $\lambda$ and $\theta-\lambda$. In each remaining complementary pair, the inner products with $\lambda$ sum to one, placing one root in layer one and the other in layer two.

For $r$ in layer one, $r-\lambda$ is a Levi root. When the top coordinate is one, its root group translates the $r$-coordinate in layer one and makes all other changes farther down. These root groups commute since the inner product of a Levi root with $\lambda$ has absolute value at most one. Thus each label admits a unique translation clearing layer one. By \eqref{eq:C.5} this leaves a single label of multiplicity one.

Every root group preserving the layers must fix this label. The simple roots perpendicular to both $\theta$ and $\lambda$ comprise all simple roots except $\alpha_0$ and its neighbor, so they span the common orthogonal complement. A root in layer two lies outside the plane spanned by $\theta$ and $\lambda$ and can therefore be moved by one of these simple roots or its negative. For a fixed root, distinct source coordinates move to distinct targets. Thus layer two vanishes. If the bottom coordinate were nonzero, an opposite root group would produce a component in layer two from the bottom while preserving the top and layer one, a contradiction. The unique label is therefore the pure top vector.

In the split case the Levi Weyl group can move any nonzero label to one with nonzero top coordinate. Indeed, every root of degree one except $\theta-\alpha_0$ can be raised by adding a simple Levi root, and this process leads to the top root. The torus also provides arbitrary nonzero scalings.

In the twisted case \({}^2E_6\), the top and bottom roots are fixed and the translation group for layer one still has order $Q^{j-1}$ after descent. Two Levi roots $g,g'$ interchanged by the graph automorphism are orthogonal, as one sees from the interval description of the roots of $A_5$. The twisted root group acts by $x_g(t)x_{g'}(t^Q)$ for $t\in\mathbb F_{Q^2}$. Each factor has degree at most one in its own parameter, so the product has degree at most $Q+1<Q^2$ in $t$. If this group fixes a vector or preserves a subspace over the extension field, taking the coefficients of $t$ and $t^Q$ gives the same conclusion for each of the two absolute root groups. For a fixed root the linear coefficient suffices. If a nonzero label could never be moved to one with nonzero top coordinate, the span of its orbit over the extension field would lie in the hyperplane with zero top coordinate and would be invariant under all absolute Levi root groups. This contradicts the Weyl group transitivity just proved.

It follows that all labels in $V^Z$ are singular for the quadratic form $F$ on $W$. Here $F(w)$ is the parameter in $Z$ of the square of any lift of $w$, and its polar form is the commutator pairing. In absolute coordinates $F$ is the sum of the products of complementary coordinates, since each coordinate root element squares to one. The pure top vector is singular, and conjugation and scaling preserve singularity.

Take a nontrivial central weight space $V_a$, with $a\in\mathbb F_Q^\times$ labeled via the field trace. The top layer and layer one span a totally singular subspace of half the dimension of $W$. Its inverse image in $R$ is an elementary abelian $2$-group. The group $R$ permutes its $Q^j$ weight lines in $V_a$ transitively. A basis chosen along the orbit gives signed permutation matrices, so the standard dot product $b$ is invariant. Let $r_w$ be a lift of $w\in R/Z$. The bilinear forms
\[
 b(r_w\,\cdot,\cdot)\qquad(w\in R/Z)
\]
have respective weights $aw$ and thus form a weight basis of the space of all bilinear forms. For a singular label we have $r_w^2=1$, so the form is symmetric.

Consequently $T(V^Z,V_a,V_a)=0$. Indeed, fixing the first argument on a weight line gives a form in the last two arguments that is both symmetric and alternating, and $p$ is odd. The central weights must sum to zero, so all other terms involving both $V^Z$ and a nontrivial central weight space also vanish. Thus $T$ splits over $V^Z$ and the sum of the remaining central weight spaces, contrary to the indecomposability of $T$ proved after the block lemma.

\paragraph{The group $F_4(3)$.}
Here the Levi factor has type $C_3$. In standard coordinates the fourteen weights of degree one are the eight weights $\pm e_1\pm e_2\pm e_3$ and the six weights $\pm e_i$. To read these off from the roots of $F_4$, take $u_1+u_2$ as the highest root and use $(u_1-u_2)/2$, $(u_3+u_4)/2$, $(u_3-u_4)/2$ as $e_1,e_2,e_3$, respectively. The coordinate sums $3,1,-1,-3$ define the four layers. The six weights in the first layer below the top are shown in Figure~\ref{fig:cube}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \begin{scope}[shift={(-3.6,-.27)}]
    \coordinate (o) at (0,0);
    \coordinate (a) at (-1.78,-.66);
    \coordinate (b) at (1.36,-.76);
    \coordinate (c) at (0,2.25);
    \coordinate (ab) at ($(a)+(b)$);
    \coordinate (ac) at ($(a)+(c)$);
    \coordinate (bc) at ($(b)+(c)$);
    \coordinate (abc) at ($(ab)+(c)$);
    \draw[dashed] (ab)--(abc)--(ac) (abc)--(bc);
    \draw (a)--(ab)--(b)--(bc)--(c)--(ac)--cycle
          (a)--(o)--(b) (o)--(c);
    \draw[thin] (a)--(b)--(c)--cycle;
    \foreach \p in {a,b,c,o,ab,ac,bc,abc}
      \node[solidpoint] at (\p) {};
    \foreach \p in {ab,ac,bc}
      \node[openpoint] at ($(o)!.5!(\p)$) {};
    \node at (.34,.12) {$\lambda$};
  \end{scope}
  \begin{scope}[shift={(3.0,-.15)}]
    \coordinate (l) at (-2.0,-.95);
    \coordinate (r) at (2.0,-.95);
    \coordinate (t) at (0,1.65);
    \draw (l)--(r)--(t)--cycle;
    \node[solidpoint,label=below:{$\lambda-2e_1$}] at (l) {};
    \node[solidpoint,label=below:{$\lambda-2e_2$}] at (r) {};
    \node[solidpoint,label=above:{$\lambda-2e_3$}] at (t) {};
    \node[openpoint,label=left:$e_2$] at ($(l)!.5!(t)$) {};
    \node[openpoint,label=right:$e_1$] at ($(r)!.5!(t)$) {};
    \node[openpoint,label=below:$e_3$] at ($(l)!.5!(r)$) {};
  \end{scope}
\end{tikzpicture}
\caption{The first layer below $\lambda=e_1+e_2+e_3$ for $F_4(3)$. The plane of coordinate sum one cuts the cube in a triangle with vertices $\lambda-2e_i$ and side midpoints $e_i$.}
\label{fig:cube}
\end{figure}

With top coordinate one, the roots $-2e_i$ and $-e_i-e_j$ translate the six coordinates of layer one. The only root string coefficients needed are one and two, both nonzero. By \eqref{eq:C.5} a unique label remains after clearing layer one. The roots $e_i-e_j$ can move every coordinate of layer two, so that layer vanishes. The roots $2e_i$ move the bottom coordinate upward, so it too vanishes.

The stabilizer of the pure top line is the parabolic stabilizing a totally isotropic three-space. Indeed, the positive root groups and the root groups for $e_i-e_j$ preserve the line, and its Weyl group stabilizer consists only of coordinate permutations. The assertion follows by the Bruhat decomposition. Counting totally isotropic three-spaces and allowing for torus scalings gives the orbit length $2(3+1)(3^2+1)(3^3+1)=2240$ for the pure top vector. Hence
\[
 n\ge 2\cdot3^7+2240=6614>\sqrt{(3^4+1)(3^{12}-1)+1},
\]
contrary to \eqref{eq:C.2}.

\subsection{\texorpdfstring{$E_7$ and $E_8$ over $\mathbb F_2$}{E7 and E8 over the field of two elements}}\label{sec:C.5}

When $Q=2$, each root group is determined by its unique involution. Let $C$ be the conjugacy class of these involutions and write $x_a$ for the involution corresponding to the root $a$. Both groups have trivial outer automorphism group and trivial center, so $\Gamma=N$. We use weights missing from the permutation module $kC$ to determine the dimension of the nontrivial central weight space.

In the hyperplane of $\mathbb R^9$ on which the coordinate sum is zero, the roots of $E_8$ are
\[
 d_{ij}=e_i-e_j,\qquad \pm h_{ijk}=\pm\left(e_i+e_j+e_k-\tfrac13\sum_{l=1}^9 e_l\right).
\]
The roots perpendicular to $d_{78}$ form $E_7$. Write $a_{ij}=-h_{ij9}$.

Choose a grading of the roots and let $P$ be the parabolic generated by the root groups of nonnegative degree. In its unipotent radical choose a normal elementary abelian subgroup $D$ generated by coordinate root groups. Label the weights of $D$ by binary coordinates, using the same letter for a coordinate root and the corresponding single-coordinate label. Since the centralizer of a root element contains a conjugate of the Borel subgroup, the Bruhat decomposition gives a representative $x_a$ in each $P$-orbit on $C$. Thus each weight occurring in $kC$ can be moved by $P$ to one supported on
\[
 \{r:x_r\in D,\ (a,r)<0\}. \tag{C.6}\label{eq:C.6}
\]
Indeed, the other coordinate root elements fix $x_a$ and hence act trivially on every weight occurring on its $D$-orbit.

\paragraph{The twenty-seven coordinates for $E_7$.}
Give a root $r$ degree $r_7-r_9$. All positive degrees are one, and the corresponding root groups generate $D$. Arrange the coordinates for
\[
 a_{ij},\quad d_{i9},\quad h_{i78}\qquad(1\le i<j\le6\ \text{or}\ 1\le i\le6)
\]
as an alternating matrix $M$ of order six and two vectors $v,w$, respectively. Over $\mathbb F_2$ consider the cubic
\[
 F=\operatorname{Pf}(M)+v^{\mathsf T}Mw.
\]
This is the sum of the products of coordinates over all triples of pairwise orthogonal coordinate roots. A triple of roots $a_{ij}$ corresponds to a perfect matching, and the other triples have the form $a_{ij},d_{i9},h_{j78}$. Each triple sums to $\eta=e_7+e_8-2e_9$. Since every root $a$ satisfies $(a,\eta)=2(a_7-a_9)\ge-2$, the support in \eqref{eq:C.6} cannot contain a whole triple.

The dual action of a root element of degree zero with root $g$ is $X_r\mapsto X_r+X_{r+g}$, with absent coordinates read as zero. The inner products of a triple with $g$ sum to zero, so either they all vanish or they are $-1,1,0$ in some order. In the latter case order the triple $r,s,t$ accordingly. The new term $X_{r+g}X_sX_t$ cancels with the new term from $r+g,s-g,t$. Thus $F$ is invariant and every weight with $F=1$ is missing from $kC$.

To reduce a label to a pure matrix, first use root reflections to reposition its nonzero coordinates. Two distinct coordinate roots with inner product one differ by a root, and reflection in that root interchanges them. The coordinate list shows that these edges connect all coordinates, so we can arrange that a nonzero label has $a_{12}$-coordinate one. For each coordinate $r$ with $(r,a_{12})=1$, use the root group for $a_{12}-r$ to clear it without changing the leading coordinate or the other coordinates in the same layer.

The ten remaining coordinates are $a_{ij}$ for $3\le i<j\le6$ and $v_1,v_2,w_1,w_2$. They form five pairs with sum $\eta-a_{12}$. Any two distinct coordinate roots outside a common pair have inner product one. If any of the ten coordinates is nonzero, we can again use reflections in difference roots to move a nonzero entry to $a_{34}$. The root groups for $a_{34}-r$ then clear the other eight positions, with only $a_{56}$ subject to further change. This leaves pure matrices of ranks $2,4,6$.

Rank six cannot occur in $V$. Let $B$ run through the matrices of multiplication by elements of $\mathbb F_8$ on the three-dimensional binary space. The matrices
\[
 \begin{pmatrix}0&B\\B^{\mathsf T}&0\end{pmatrix}
\]
form a three-dimensional subspace whose seven nonzero elements all lie in the rank-six orbit. Suppose their common multiplicity is $m>0$. Fix a nonzero element and choose two disjoint pairs of nonzero elements, each summing to the chosen element. Every difference of distinct labels is missing from $kC$, so the two-pair injection in the missing-weight lemma gives $2m^2\le m$, a contradiction. Rank four is also impossible. Both $a_{12}+a_{34}$ and $a_{13}+a_{56}$ lie in this orbit, but their sum has $F=1$. The target of the injection is therefore zero.

Thus all labels occurring in $V$ are singular points of $F$. Indeed, every partial derivative vanishes at zero and at each single-coordinate label, and the assertion follows by invariance.

\paragraph{The thirty-six coordinates for $E_8$.}
Give $r$ degree $-3r_9$ and let the root groups of degrees two and three generate $D$. The coordinates are $a_{ij},d_{i9}$ with indices $i,j$ from $1$ to $8$. Write a weight as $(M,v)$ with $M\in\Lambda^2\mathbb F_2^8$ and $v$ a covector. The difference roots give the natural action of $\mathrm{SL}_8(2)$, while a root $h_{ijk}$ of degree one adds to $M$ the contraction of $e_i\wedge e_j\wedge e_k$ by $v$. Thus for fixed $v\ne0$ we can translate by all of $\Lambda^2\ker v$.

Weights $(M,0)$ with $M$ invertible are missing from $kC$. The roots for the four edges of a perfect matching sum to $\tfrac13\sum_{i=1}^9 e_i-3e_9$. Their sum has inner product $-3a_9\ge-3$ with every root $a$, so the support in \eqref{eq:C.6} contains no perfect matching. When $v=0$ the root groups of degree one leave $M$ unchanged, and the Levi factor preserves rank.

Repeating the multiplication matrix argument with $\mathbb F_{16}$ excludes pure weights of rank eight. Two nonsingular blocks of size four with disjoint supports exclude rank four. To exclude rank six, use the alternating block matrix above with
\[
 B_1=\operatorname{diag}(1,0,I_2),\qquad
 B_2=\operatorname{diag}\left(0,1,\begin{pmatrix}0&1\\1&1\end{pmatrix}\right).
\]
Both matrices have rank three and their sum is invertible. Thus pure weights have rank zero or two.

If $v\ne0$, we must have $Mv=0$. Otherwise the linear group fixing $v$ can move $Mv$ to another nonzero vector. The two weights differ by $(B,0)$ with $Bv\ne0$. Choose coordinates with $v=e_1^*$ and $Bv=e_2$. Using the root groups of degree one, we can change the alternating submatrix on coordinates $2$ through $8$ of one of the two weights so as to make $B$ invertible. This again contradicts the injection in the missing-weight lemma.

\paragraph{Return to the highest root group.}
In both groups take $z=x_{a_{12}}$ and $y=x_{a_{34}}$. Let $D_1$ be generated by the eight coordinate root elements in $D$ whose roots have inner product one with both $a_{12}$ and $a_{34}$. The restrictions on weights above give
\[
 V^{D_1}\cap V_{z=-1}\cap V_{y=-1}=0. \tag{C.7}\label{eq:C.7}
\]
Indeed, such a weight would have $M_{12}=M_{34}=1$ and all four cross entries $M_{13},M_{14},M_{23},M_{24}$ zero. In $E_7$ we would also have $v_5=v_6=w_5=w_6=0$, giving $\partial F/\partial M_{56}=1$. In $E_8$ the support of $v$ lies in the first four positions and the leading block of order four in $M$ is invertible. Thus $Mv=0$ forces $v=0$, contrary to the rank bound of two for pure weights.

Take $a_{12}$ as the highest root. Then $C_N(z)=R\rtimes L_0$, where $L_0$ has type $D_6(2)$ or $E_7(2)$, respectively, and $R$ is extraspecial of order $2^{1+2j}$ with $j=16$ or $28$, respectively. Indeed, the highest root parabolic fixes $z$ over $\mathbb F_2$, and conversely a Weyl group element in the Bruhat decomposition fixing $z$ must fix its root. The centralizer has at most five orbits on $C$, corresponding to inner products $2,1,0,-1,-2$. The Weyl group of the subsystem perpendicular to the highest root is transitive on the roots of degree zero and on those of degree one separately. Negation gives the result for degree $-1$. The coset bound yields
\[
 \dim\operatorname{End}_{C_N(z)}V\le 1+\lfloor\sqrt{2(5-1)}\rfloor=3 .
\]

Write $V=V_+\oplus V_-$ for the two eigenspaces of $z$. As an $R$-module, $V_-=\Sigma\otimes k^m$, where $\Sigma$ is the unique simple module with nontrivial central character and has dimension $2^j$. To construct it, take one root from each complementary pair of degree one to obtain a totally singular subspace of half the dimension of $R/Z$. Induce a linear character of its inverse image that is nontrivial on the center. Different cosets give distinct weights, so the induced module is simple. Its squared dimension accounts for the entire contribution to the sum of squares left by the linear characters.

We have $D_1\le R$ and $z\notin D_1$, since the eight coordinates of $D_1$ are independent modulo the center. By the commutator pairing all weights of $D_1$ occur in $\Sigma$ with equal multiplicity, so $\Sigma^{D_1}\ne0$. The element $y\in L_0$ normalizes $R$ and hence acts on $V_-$ as $Y\otimes D'$ by Schur's lemma. By \eqref{eq:C.7} this tensor product acts as the identity on $\Sigma^{D_1}\otimes k^m$, so $D'$ is scalar. The same holds for all $L_0$-conjugates of $y$, which generate $L_0$. Thus every element of $I\otimes M_m(k)$ on $V_-$ commutes with the centralizer. Including the projection onto the nonzero space $V_+$ gives $1+m^2\le3$, hence $m=1$.

We conclude that $\dim V_-=2^j$. The weight count in Section~\ref{sec:C.3} now gives \eqref{eq:C.5} also for $Q=2$. The four-layer elimination and alternation argument of Section~\ref{sec:C.4} exclude both groups.

\subsection{The octagon of the large Ree groups}\label{sec:C.6}

Let $N={}^2F_4(Q)$ with $Q=2^f\ge8$ and $f$ odd. For a non-self-dual simple module,
\[
 n\ge d_0=\sqrt{Q/2}(Q^2-1)(Q^3+1).
\]
We use \href{https://arxiv.org/pdf/0910.1991\#page=21}{Himstedt, Theorem~6.1, Remark~(a) at the end of Section~6, and Tables~A.1 and~C.5}, where $q^2$ corresponds to our $Q$. In characteristic three the only nontrivial modules that might fall below the bound are $\varphi_{18}$ and $\varphi_{21}$. If either were non-self-dual and below the bound, its dual would also be below the bound, forcing the two to be dual to one another. The unipotent character $\chi_{18}$ is real-valued because its degree is unique among the unipotent characters. Its reduction has multiplicities one and zero in these two columns, respectively, excluding this possibility.

By \href{https://www.math.auckland.ac.nz/~henrik/doc/alg_twisted.pdf\#page=44}{B\"a\"arnhielm, Proposition~2.34}, the center $X$ of the centralizer of an involution of type $2A$ has order $Q$, and a cyclic quotient of the corresponding parabolic $P$ acts regularly on $X\setminus\{1\}$. We can identify $X$ with the additive group of the field. Its conjugates form the point set of the Ree--Tits generalized octagon of order $(Q,Q^2)$, as described in
\href{https://arxiv.org/pdf/1508.05746\#page=5}{Morgan and Popiel, Section~5}.
The number of points also follows from the group order formula and the fact that the derived Levi subgroup of $P$ is $\operatorname{Sz}(Q)$. It is
\[
 v=(Q+1)(Q^3+1)(Q^6+1).
\]

First consider the zero weight of $X$. In the notation of
\href{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/AAED9343A446C286CEC90F7C1FBD4F09/S1461157000000012a.pdf/character-table-of-a-borel-subgroup-of-the-ree-groups-2f4-q2.pdf}{Himstedt and Huang, Table~1},
$U_{11}U_{12}$ is elementary abelian of order $Q^2$ and $U_{12}$ is the center of a Sylow $2$-subgroup. Each element of this elementary abelian group has at most $Q$ conjugates within the Sylow subgroup, since the only commutator that can change it is $[\alpha_3(t),\alpha_{11}(u)]=\alpha_{12}(tu)$. Thus the $2$-part of its centralizer order is at least $Q^{11}$, excluding type $2B$, for which the $2$-part is only $Q^{10}$. Hence the $Q^2-1$ nonidentity elements are all conjugate. The group $U_{12}$ is one of the conjugates of $X$, since it contains the center of the centralizer of any of its nonidentity elements and the two have the same order. Counting eigenvalues on the group of order $Q^2$ gives equal multiplicities for all its nontrivial weights. On restriction to $X$ every weight therefore occurs.

Any two root groups are normalized by a common split torus, and the point stabilizer normalizes the group of scalar multiplications on the parameters. Thus \eqref{eq:C.3} applies. If $Q\ge32$, then
\[
 d_0^2/v=\frac{Q(Q-1)^2(Q+1)(Q^3+1)}{2(Q^6+1)}
 >\frac{Q-2}{2}> f+2 ,
\]
contradicting $n^2-1\le(f+1)v$ from \eqref{eq:C.3}.

It remains to consider $Q=8$. Here $d_0=64\,638$, $v=1\,210\,323\,465$ and $\dim D\le3v$. To bound $\dim A$, consider the collinearity graph on the points of the octagon. Partition the points into five layers according to their distance from a fixed point. Since the incidence graph has girth sixteen, the number of neighbors in layer $j$ of a point in layer $i$ is the $(i,j)$-entry of the following matrix, with rows and columns numbered from zero.
\[
 \begin{pmatrix}
 0&520&0&0&0\\
 1&7&512&0&0\\
 0&1&7&512&0\\
 0&0&1&7&512\\
 0&0&0&65&455
 \end{pmatrix}
\]
The eigenvalues of the adjacency matrix of the graph and their multiplicities are
\[
 \setlength{\tabcolsep}{1.05em}
 \begin{tabular}{cccccc}
 \toprule
 $\lambda$ & $520$ & $7$ & $39$ & $-25$ & $-65$\\
 \midrule
 $m$ & $1$ & $545\,261\,600$ & $201\,301\,200$ & $461\,921\,616$ & $1\,839\,048$\\
 \bottomrule
 \end{tabular}
\]
Write $M$ for the matrix of order five above. Its characteristic polynomial gives the five eigenvalues in the table. For any choice of base point, the powers of the adjacency matrix applied to its indicator function are determined by the action of $M$ on functions constant on each layer. The characteristic polynomial of $M$ therefore annihilates the full adjacency matrix. The equations $\sum_\lambda m_\lambda\lambda^i=v(M^i)_{00}$ for $0\le i\le4$ give the stated multiplicities.

Each rational eigenspace is $\Gamma$-invariant. Intersecting the successive partial sums of these eigenspaces with the integral point lattice gives an invariant filtration by saturated sublattices. The successive quotients retain their dimensions upon reduction. Since $A$ is a simple composition factor of the point permutation module, its dimension is at most the largest multiplicity in the table. Thus
\[
 n^2-2\le\dim A+\dim D\le545\,261\,600+3v<64\,638^2-2 ,
\]
contrary to $n\ge d_0$.

\section{The character table calculations}\label{sec:D}

We use characters to test the conditions on representations in Section~\ref{sec:5.1}.
When the modular character table is complete, we decompose tensor products and exterior powers directly.
In the remaining cases we use blocks of ordinary characters, restrictions to subgroups and multiplicities in fixed spaces.
Row numbers, block numbers and class names follow CTblLib.

\subsection{Tests with complete character tables}\label{sec:D.1}

Write $o=|\operatorname{Out}(N)|$ and let $U,B$ be as in Section~\ref{sec:4.2}.
Restrict either summand to $N$ and choose a simple submodule.
Its conjugates, at most $o$ in number, span the summand.
Thus each restriction is a direct sum of at most $o$ simple modules of the same dimension.
All are nontrivial, since the lemma on conjugate differences shows that a traceless matrix fixed by $N$ modulo scalars is itself scalar.

We obtain four necessary conditions on a candidate $\widetilde N$-module $V$.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item $V$ is faithful and not self-dual, $n>3$ and $(n^2-2)^2\le 2o|N|$.
The center of $\widetilde N$ has order one or three.
\item $n^2-\tau=ia+jb$, where $1\le i,j\le o$ and $a,b$ are degrees of nontrivial simple $N$-modules.
\item The trivial module occurs exactly $\tau$ times in $V\otimes V^\vee$.
The remaining composition factors have at most two distinct degrees and total multiplicity between $2$ and $2o$.
\item $V^\vee$ occurs in $\Lambda^2 V$ and the trivial module occurs in $\Lambda^3 V$.
These conditions come from the first product and the first trilinear form, respectively.
\end{enumerate}

All multiplicities are composition multiplicities.
We represent characters by rows of the \href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/}{GAP Character Table Library}.
For tensor products we multiply rows pointwise, and for exterior powers we use the power maps.
On the $p$-regular classes, multiplication on the right by the inverse of the irreducible Brauer character table gives the composition multiplicities.
One ordinary table covers all characteristics with $p\nmid|\widetilde N|$, denoted by $0$ in the program.
In characteristic three, a central element of order three acts trivially on a simple module.
In all other characteristics we test the faithful modules of the triple covers over the algebraic closure.

The following table uses ATLAS notation.
The exceptional isomorphisms place $L_2(Q)$ for $Q=4,5,9$ among the alternating groups.

\begin{center}
\small
\setlength{\tabcolsep}{1.65em}
\begin{tabular}{ll}
\toprule
Family & Simple groups tested \\
\midrule
Alternating & $A_5$ through $A_{15}$ \\
Linear of degree two & $L_2(Q)$ for $Q=7,8,11,13,17,19,23,25,27,29,31,49,81$ \\
Other linear & $L_3(2),L_3(3),L_3(4),L_4(3),L_5(2),L_6(2)$ \\
Unitary & $U_3(3),U_3(4),U_3(8),U_4(2),U_4(3),U_5(2)$ \\
Symplectic and orthogonal & $S_6(3),O_7(3),O_{10}^+(2),O_{10}^-(2)$ \\
Exceptional and Tits & $\mathrm{Sz}(8),\mathrm{Sz}(32),G_2(3),G_2(4),F_4(2)$, $E_6(2),{}^2E_6(2),{}^2F_4(2)'$ \\
Sporadic & All twenty-six groups \\
\bottomrule
\end{tabular}
\end{center}

We also examine the triple covers of the following fifteen groups,
\[
 \begin{gathered}
 A_6,A_7,L_3(4),U_3(8),U_4(3),O_7(3),G_2(3),{}^2E_6(2),\\
 M_{22},J_3,\mathrm{McL},\mathrm{Suz},\mathrm{O'N},\mathrm{Fi}_{22},\mathrm{Fi}_{24}'.
 \end{gathered}
\]
For $U_4(3)$ we take both covers.
For the sporadic groups the program uses the uniform upper bound two on the order of the outer automorphism group.

Counting different table names for isomorphic groups separately, we have $451$ pairs of a table name and a characteristic.
The direct calculation applies to $398$ pairs and leaves the six rows listed in Section~\ref{sec:5}.

\subsection{Ruling out entire blocks with ordinary characters}\label{sec:D.2}

The next table lists the remaining $53$ pairs.
The group name denotes the perfect lift $\widetilde N$ of $N$ on $V$.
For a triple cover we consider only representations faithful on the center.

\begin{table}[!ht]
\centering
\small
\setlength{\tabcolsep}{2.1em}
\begin{tabular}{ccc}
\toprule
$\widetilde N$ & $p$ & Ruled out in \\
\midrule
$\mathrm{Co}_1$ & $3,5$ & D.2 \\
$\mathrm{Fi}_{24}'$ & $3,5,7,13$ & D.2 \\
$\mathbb B$ & $3,5,7,19,47$ & D.2 \\
$E_6(2)$ & $3,5,7,13,17,31,73$ & D.2 \\
${}^2E_6(2)$ & $3,5,7$ & D.2 \\
$3.{}^2E_6(2)$ & $5,7,11,13,17,19$ & D.2 \\
$\mathrm{Ly}$ & $3,5$ & D.3 \\
$\mathrm{Th}$ & $3,5,7$ & D.4--D.5 \\
$J_4$ & $3,11,23,29,31,43$ & D.4--D.5 \\
$3.\mathrm{Fi}_{24}'$ & $5,7,13,17,29$ & D.4, D.6 \\
$\mathbb M$ & $3,5,7,11,13,29,41,47,59,71$ & D.4, D.7--D.8 \\
\bottomrule
\end{tabular}
\end{table}

From now on write $E=\mathcal M$ and $D=V\otimes V$, and take composition factors over the algebraic closure.

We use $\operatorname{tr}(g)$ for the matrix trace in the ground field.
The Brauer character $\phi$ of $V$ takes complex values and is defined on elements of order prime to $p$.
A superscript $0$ denotes restriction of an ordinary character to these elements.
Projecting the surjective decomposition map onto a given block shows that every irreducible Brauer character is an integral linear combination of the restrictions of ordinary characters in that block.
The reduction of an individual ordinary character is a nonnegative integral combination of irreducible Brauer characters.
For the decomposition map, blocks of defect zero and projective characters see Serre~\cite[Part~III]{Serre} and \emph{Computational Modular Character Theory}~\cite[Chapter~2]{CoMoChaT}.
We take ordinary tables, power maps, subgroup class fusions and the available modular tables from the
\href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/}{GAP Character Table Library}.

\paragraph{Products of two classes.}
Put $\delta(g)=\operatorname{tr}(g)-\operatorname{tr}(g^{-1})$.
This function cannot vanish identically.
Otherwise $V$ and $V^\vee$ would have the same trace on the group algebra.
The two distinct absolutely simple modules correspond to different matrix factors in the semisimple quotient.
Taking a rank-one diagonal idempotent in one factor and zero in the other gives a contradiction.

Choose an involution class $C$ and a real class $X$ of elements of order greater than two, both invariant under the automorphisms induced by $\Gamma$.
Consider the images in $D_0$ of
\[
  \langle t-u\mid t,u\in C\rangle,\qquad
  \langle x-x^{-1}\mid x\in X\rangle.
\]
The first image is nonzero by the lemma on conjugate differences.
For the second, $x$ is conjugate to its inverse, so if $x-x^{-1}$ were scalar it would equal its negative, giving $x=x^{-1}$.

The two images are orthogonal if and only if $\delta$ vanishes on $CX$.
Indeed,
\[
  \operatorname{tr}\bigl(t(x-x^{-1})\bigr)=\delta(tx).
\]
Orthogonality makes the right side independent of $t\in C$.
Conjugating $x$ to its inverse then leaves the value unchanged and also negates it, so it is zero.
Make a table with rows indexed by $C$ and columns by $X$, marking a cell zero when the two images are orthogonal.
If two rows have a zero in a common column, both row submodules are the orthogonal complement of the simple module for that column.
Hence the two rows have zeros in exactly the same columns.

Fix a block and mark $\delta$ as zero on every $p$-regular class where all ordinary characters of the block are real.
For a sufficiently large power $h$ of $p$, we have $\delta(g^h)=\delta(g)^h$, so we can transfer the known zeros to all elements with the corresponding power classes.
Use the class multiplication coefficients of the ordinary table to find the classes in each $CX$.
Mark the cell zero if all its classes are known zeros.
Apply the preceding rule to add new zero cells.
For each new cell mark all its classes, their inverses and all classes with the same $h$th power classes as zeros of $\delta$.
Repeat until nothing changes.
If every class is marked, the block cannot contain $\phi$.

This eliminates the first five rows of the table and $p=5,7,11$ in the sixth.
Where outer automorphisms are involved, we use only classes uniquely determined by element order and class size together.
For the \href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/3.2E6\%282\%29.html}{triple cover $3.{}^2E_6(2)$} in characteristics $13,17,19$, each remaining block allows nonzero values only on one pair of classes of elements of order six.
If a generator $z$ of the center acts as $\zeta I$, then $0=\delta(z)=n(\zeta-\zeta^{-1})$, so $p\mid n$.

Each of these primes divides the group order just once.
Let $P$ be a Sylow subgroup of order $p$.
Take any projection onto a direct summand of $V|_P$ and sum its conjugates over the left cosets of $P$ in $\widetilde N$.
The sum is scalar and has trace zero.
Since the index is prime to $p$, the rank of the projection is divisible by $p$.
The indecomposable modules for $P$ are single Jordan blocks of sizes one through $p$, so $V|_P$ is free.
The same index condition makes $V$ a direct summand of the module induced from its restriction to $P$.
Thus $V$ is projective simple and comes from an ordinary character of defect zero.

By \eqref{eq:18} and $|\operatorname{Out}N|=6$, we may use the bound $(n^2-2)^2\le12|\widetilde N|$.
The ordinary table leaves two rows, no rows and two rows, respectively, all of degree $46683$.
For each such row $\chi$, the product $\chi\bar\chi$ has thirteen ordinary constituents of nine distinct degrees.
Each of the two simple $\Gamma$-modules restricts to at most six constituents of equal degree, so $E|_N$ has length at most fourteen.
At most one ordinary constituent can therefore have more than one composition factor on reduction.
At least eight degrees survive, whereas the trivial module and the two restrictions allow at most three.

\subsection{Elements of order three in the Lyons group}\label{sec:D.3}

We use the \href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/Ly.html}{ordinary table, subgroup tables and class fusions for $\mathrm{Ly}$}.
By Section~\ref{sec:D.2} only the principal block remains in characteristics three and five.
The class $C=3a$ consists of $v=9606125$ inverse pairs, with stabilizer $H=3.\mathrm{McL}.2$ for a pair.
On $p$-regular classes the ordinary characters of the principal block take nonreal values only at orders $11,22,33$, with the last order omitted in characteristic three.
The $p$-regular parts of elements of $CC$ avoid all these classes.

For $x\in C$ consider the conjugate differences of $x+x^{-1}$ and the elements $x-x^{-1}$.
These two families are orthogonal under the trace pairing, since in the expanded product the traces agree in each inverse pair.
As $x$ is conjugate to its inverse, the difference is nonzero and nonscalar.
For the sum we treat the two characteristics separately.

In characteristic five, if the only eigenvalues were the two nontrivial cube roots of unity, each nonzero entry of $T$ in an eigenbasis would involve vectors from a single eigenspace.
The form would split along a direct sum, contrary to the argument following the block lemma.
Since $x$ is nonscalar and conjugate to its inverse, all three roots occur.
Thus $x+x^{-1}$ is nonscalar.

In characteristic three we show that $(x-I)^2\ne0$.
Take a subgroup $5^{1+4}{:}4S_6$ and write $F$ for its normal extraspecial subgroup.
The subgroup class lying in $C$ has size $1000$.
We may therefore choose $x$ in this subgroup with $x$ not centralizing $F$, since otherwise the class size would divide $4|S_6|$.
It fixes the center of $F$ and acts nontrivially on $F/Z(F)$, since the automorphisms acting trivially on both the quotient and the center form a $5$-group.
Choose $u\in F$ whose image $a$ in the quotient has three distinct conjugates $a,b,c$ under $x$.
On a weight space for a nontrivial central character of $F$, representatives of distinct elements of $F/Z(F)$ give linearly independent matrices.
Indeed, the commutator pairing puts them in distinct weight spaces for conjugation.
It follows that
\[
  (u+u^x+u^{x^2})^2\ne0.
\]
Only $u^2$ contributes to the weight $2a$, since $2a=b+c$ would imply $3a=3b$ by cyclic permutation.
Yet if $x=I+D$ with $D^2=0$, direct expansion gives $DuD$ inside the parentheses, and its square is zero.
Thus $x+x^{-1}$ differs from $2I$ by the nonzero nilpotent matrix $(x-I)^2$, so it is nonscalar.

The two nonzero images are therefore the two summands of $D_0$.
Sums and differences on inverse pairs give the permutation module and the signed permutation module.
Their ordinary irreducible constituents have degrees
\[
 \begin{aligned}
 &1,\ 45694,\ 1534500,\ 3028266,\ 4997664,\\
 &1152735,\ 3073960,\ 5379430,
 \end{aligned}
\]
respectively.
Intersecting the successive partial sums of the ordinary irreducible summands with an invariant lattice gives a saturated filtration.
Reduction modulo $p$ preserves the dimension of each layer.
Hence the dimension of a simple subquotient is at most the largest degree in the corresponding list.
We obtain
\[
  n^2-2\le4997664+5379430,\qquad n\le3221.
\]

\paragraph{The imaginary part and a lower bound on the degree.}
Let $\chi$ be the first ordinary character of degree $2480$.
We claim that every non-self-dual absolutely irreducible Brauer character $\phi$ of degree at most $3221$ in the principal block satisfies
\[
  \phi(1)\ge2480,\qquad
  \phi-\bar\phi=\pm(\chi-\bar\chi)^0.
\]

For each subgroup in the following table, restrict the ordinary rows of the principal block to the $p$-regular classes of the subgroup and multiply on the right by the inverse of its Brauer table.
Place the resulting matrices side by side.
The multiplicity vector of $\phi$ lies in the rational row space of the combined matrix.
Restriction preserves rank on the subspace of differences of characters and their complex conjugates, so these multiplicities determine $\phi-\bar\phi$.
We perform the calculation for every possible class fusion, identifying matrices that differ by a permutation of columns of equal degree.

\begin{center}
\small
\setlength{\tabcolsep}{1.26em}
\begin{tabular}{cccccc}
\toprule
$p$ & Subgroups & \shortstack{Possible\\fusions} & \shortstack{Distinct\\matrices} &
\shortstack{Antisymmetric\\rank} & \shortstack{Remaining\\pivots} \\
\midrule
3 & $3.\mathrm{McL}.2,\ G_2(5)$ & $4,20$ & $1,1$ & 2 & 7 \\
5 & $3.\mathrm{McL}.2$ & 4 & 2 & 3 & 15 \\
\bottomrule
\end{tabular}
\end{center}

Order the columns by decreasing degree $d$ of the simple subgroup modules and take reduced row echelon form.
Pivot coordinates of degree greater than $3221$ must vanish.
Each remaining pivot coordinate is an integer from zero to $\lfloor3221/d\rfloor$.
After each choice, the upper and lower bounds on the remaining terms give an interval for every coordinate.
Each interval must contain a nonnegative integer, and the coefficients must satisfy the divisibility conditions obtained by clearing denominators.
Multiply the lower bounds for the coordinates by their degrees and sum separately for each subgroup.
The largest sum is a lower bound for $n$.

The last pivot has degree one and its entire row is nonnegative and self-dual.
It leaves the antisymmetric part unchanged and cannot lower the degree bound already obtained.
For the other pivots there are four choices giving a nonreal character in characteristic three, and twenty for each of the two matrices in characteristic five.
In every case the lower bound is at least $2480$, and the antisymmetric part is the difference given by row~2 or its negative.

Since $\chi^0$ is itself nonreal and in the principal block, it has a non-self-dual simple constituent.
The lower bound on the degree forces $\chi^0$ to be irreducible.
Linear independence of distinct irreducible Brauer characters now gives $\phi=\chi^0$ or $\bar\chi^0$.

Thus $n=2480$ and $\operatorname{tr}(x)=104$.
Let $\epsilon$ be the eigenvalue corresponding to the sums.
For the differences we have $\Phi(x-x^{-1})=-\epsilon(x-x^{-1})$, since conjugacy of $x$ to its inverse forces the scalar term in lifting the equation to vanish.
Also $\Phi(x+x^{-1})-\epsilon(x+x^{-1})$ is fixed by the group modulo scalars, so it is scalar by perfectness and Schur's lemma.
Hence
\[
  \Phi(x)=\epsilon x^{-1}+hI,\qquad
  \Phi(x^{-1})=\epsilon x+hI.
\]
Substitution in \eqref{eq:8} gives $h=\epsilon$.

In characteristic three, $d^2=n+1=0$, yet taking traces gives
$0=d\operatorname{tr}(x)=\epsilon(104+2480)\ne0$.
In characteristic five, $n=0$ in the field and we take $d=1$.
Taking traces first gives $\epsilon=1$, so $x+x^{-1}\in A$.
Comparison with $\Phi|_A=\mathrm{id}+J/2$ gives $\operatorname{tr}(x)=2$, contrary to $104\equiv4\pmod5$.

\subsection{Reading the edges of a Brauer tree from the ordinary table}\label{sec:D.4}

For the four lifts $\mathrm{Th},J_4,3.\mathrm{Fi}_{24}',\mathbb M$, the projective normalizer induces only inner automorphisms.
The three centerless simple groups have no outer automorphisms.
For the triple cover the ordinary table shows that $3.\mathrm{Fi}_{24}'.2$ has only one central element, so an outer element inverts the center of order three.
An automorphism of the quotient lifts uniquely to the perfect cover if it lifts at all.
Since conjugation by a matrix fixes the scalars, this outer automorphism cannot occur.
See the ordinary tables of
\href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/Th.html}{$\mathrm{Th}$},
\href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/J4.html}{$J_4$},
\href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/3.F3\%2B.html}{the triple cover}
and \href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/M.html}{the Monster}.

For each Galois orbit of ordinary irreducible characters of $N$, sum the degrees in that orbit.
Let $d_*$ be the largest of these sums.
Every absolutely simple $N$-module has degree at most $d_*$, since it occurs in the reduction of some ordinary irreducible character.
From $n^2=\tau+\dim U+\dim B\le2+2d_*$ we obtain upper bounds on $n$.
In the order of the four lifts above they are
\[
  19512,\quad109576,\quad906319,\quad22751856079496.
\]

Divide the ordinary table of each lift into blocks, retaining only faithful blocks for the triple cover.
If all rows of a block are real on the $p$-regular classes, the integral spanning property in Section~\ref{sec:D.2} rules out the block.

For a block of defect zero we take its unique ordinary character.
For a block of defect one we use the Brauer tree theorem of Dade~\cite{Dade}, in the form described by Alperin~\cite{Alperin}.
Edges represent irreducible Brauer characters and vertices represent ordinary irreducible characters, with all characters at the exceptional vertex counted together.
The restriction of a vertex character to the $p$-regular classes is the sum of the Brauer characters on its incident edges.
Each tree used here has at least three vertices, so identifying equal rows on the $p$-regular classes gives precisely the vertices.

Give the vertices alternating signs $s_i=\pm1$ as in Figure~\ref{fig:tree}, and let $v_i$ denote the restricted row at vertex $i$.
Removing leaves successively shows that $\sum_i s_i v_i=0$ is the unique linear relation up to a scalar.
In the calculation we choose signs using congruences between degrees and verify this equality column by column.
Uniqueness determines the signs up to a common sign.
Delete an edge and let $U$ be the vertex set on either side.
All other edge characters cancel in the signed sum, so the character on the deleted edge is
\[
  \pm\sum_{i\in U}s_i v_i.
\]
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[plate]
  \draw (-4.15,0)--(-2.62,0)--(-1.04,0)
       (-2.62,0)--(-3.35,1.0) (-1.04,0)--(-2.02,-1.03);
  \draw (1.04,0)--(2.62,0)--(4.15,0)
        (1.04,0)--(2.02,1.03) (2.62,0)--(3.35,-1.0);
  \draw[densely dashed] (-1.04,0)--node[above=2pt] {$\varphi$} (1.04,0);
  \foreach \x/\y in {-4.15/0,-1.04/0,-3.35/1.0,2.02/1.03,2.62/0}
    \node[solidpoint,label=above:{$+$}] at (\x,\y) {};
  \foreach \x/\y in {-2.62/0,-2.02/-1.03,1.04/0,4.15/0,3.35/-1.0}
    \node[openpoint,label=below:{$-$}] at (\x,\y) {};
\end{tikzpicture}
\caption{Cutting a Brauer tree at the dashed edge. In the signed sum over the left component every internal edge occurs twice with opposite signs. The sole surviving term is $\varphi$.}
\label{fig:tree}
\end{figure}

The sums on the two sides differ only in sign.
We can therefore fix one vertex and enumerate the subsets omitting it.

If complex conjugation fixes a vertex, take it as the root.
For a nonreal edge the component away from the root is disjoint from its conjugate, since the two edges are distinct and equally far from the root.
This component contains no real vertex and at most one vertex from each conjugate pair.
The two vertices of a pair have the same degree and sign, so for the degree calculation we need only record whether the pair contributes.
For the Monster there are at most twelve pairs, giving at most $2^{12}$ choices.
If the component consists of a single vertex from one pair, the edge character is the reduction of that ordinary character or its dual.

Among the blocks of defect zero and one considered here, no candidate remains for $\mathrm{Th}$ or the Monster.
For $J_4$ we are left with the characters of degree $1333$ in rows~2 and~3.
For the triple cover we are left, up to duality, with rows $109,111,113,115$ of degrees $783,64584,306153,306153$, respectively, and two positive sums of degrees $783+306153$ and $783+64584$.
Each sum is the sum of two nonzero reductions of ordinary characters and cannot be irreducible.

For $J_4$ in degree $1333$ take the subgroup \texttt{c2aj4}.
For the triple cover in degree $783$ take \texttt{3.2\textasciicircum(1+12).3U4(3).2}.
The prime divisors of their orders are $2,3,5,7,11$ and $2,3,5,7$, respectively.
Both are $p'$-groups in the respective characteristics considered here.
In each case restriction of $\Lambda^2\chi-\bar\chi$ to the subgroup gives a minimum ordinary irreducible multiplicity of $-1$.
Thus $[\Lambda^2 V:V^\vee]=0$, contradicting the surjection $\Lambda^2 V\to V^\vee$ given by $T$.

For the last three rows of the triple cover, $\chi\bar\chi$ contains at least $12,18,15$ distinct rational-valued ordinary irreducible characters, respectively.
Each ordinary constituent gives at least one composition factor on reduction, exceeding the bound of four on the length of $E$.

This rules out $\mathrm{Th}$ in characteristic three, $J_4$ in characteristics $23,29,31,43$, the triple Fischer cover in characteristics $13,17,29$, and the Monster in characteristics $29,41,47,59,71$.
In the remaining characteristics $V$ cannot belong to a block of defect zero either.
For the Monster in characteristic three, Section~\ref{sec:D.2} leaves the principal block and blocks~2 and~3.
The edge calculation excludes both of the latter.
We treat the nonprincipal blocks of positive defect for the Monster in characteristics $5,7,11,13$ in Section~\ref{sec:D.7}.

\subsection{The Thompson group and the fourth Janko group}\label{sec:D.5}

\paragraph{A constraint on both tensor products.}
For all the groups that follow we have $\Gamma=N$.
By \eqref{eq:15} and \eqref{eq:17}, $\operatorname{End}_N E$ is $k^3$ if $p\nmid n$ and $k[J]/(J^2)\times k$ if $p\mid n$.
The latter description follows by making an unknown matrix commute with every matrix in \eqref{eq:17}.
Rearrange the two copies of $V$ and the two copies of $V^\vee$ as in Section~\ref{sec:3.2}.
By \eqref{eq:13} and the observation following it we obtain a vector space isomorphism
\[
 \operatorname{End}_N E \longrightarrow \operatorname{End}_N D,
 \qquad (\mathrm{id},J,\Phi)\longmapsto(s,I,\mathcal R).
 \tag{D.1}\label{eq:D.1}
\]
Both spaces have dimension three.
For the triple cover we take endomorphisms over the lift.
The rearrangement preserves the fixed spaces of all subgroups and hence also the relative traces.
More precisely, given a family of subgroups $K$, consider for any module $Z$ the two-sided ideal
\[
 \mathcal J(Z)=\sum_K\left\{
   \sum_{g\in N/K}gFg^{-1}\ \middle|\ F\in\operatorname{End}_K Z
 \right\}.
\]
When the family consists only of $K=1$, a projection onto a direct summand belongs to this ideal if and only if that summand is projective.
This is the trace criterion for projectivity applied to the summand.
Indeed, composing $z\mapsto\sum_g g\otimes F(g^{-1}z)$ with $g\otimes w\mapsto gw$ gives the trace sum.
Conversely, take the coefficient of the identity in a splitting through the free module.

\paragraph{The Thompson group in characteristics five and seven.}
By Section~\ref{sec:D.4}, $V$ is not projective and only the principal block remains.
We show that $\mathcal J(E)=0$ for $K=1$.
The ideal cannot contain $J$, for then \eqref{eq:D.1} would make $D$ projective and hence $V$ projective.
Indeed, $V$ is a direct summand of $V\otimes V\otimes V^\vee$ by coevaluation and evaluation.
Insert a sum of dual basis pairs for the inclusion and pair the dual factor with the other copy of $V$ for the projection.

If the ideal is nonzero, the description of the endomorphism algebra shows that it contains a projection onto a nontrivial simple direct summand.
First suppose $p\mid n$.
The only possibility is the projection $(\mathrm{id}-\Phi+J/2)/2$ onto $B$.
Its image under \eqref{eq:D.1} acts on the symmetric square as $3/4$.
Multiplication by the symmetrizing projection shows that the symmetric square is projective.
Reversing the rearrangement puts $\mathrm{id}+J$ in the ideal.
This element is invertible, a contradiction.

If $p\nmid n$, write $\epsilon$ for the sign of the corresponding summand.
Its projection is
\[
 P_\epsilon=\tfrac12\bigl(\mathrm{id}+\epsilon\Phi-(1+\epsilon d)J/n\bigr).
\]
After rearrangement it acts on the symmetric square as $(1-(1+\epsilon d)/n)/2$.
If this scalar is nonzero, we again get $\mathrm{id}+J$ in the ideal.
It acts as the identity on the traceless matrices, so $U$ and $B$ are both projective simple modules.
Yet the ordinary table has no two distinct rows of defect zero whose degrees add up to one less than a square.

If the scalar is zero, then $n=1+\epsilon d$ in the field.
Since $d^2=n+1$, we get $d=2\epsilon$, the other root $-\epsilon$ giving $p\mid n$.
Now $D$ splits into the symmetric square, $\operatorname{im}\mathcal R\cong V^\vee$ and the kernel of $\mathcal R$ in the exterior square.
The rearranged projection acts as zero on the first two summands and as $-1$ on the last, so the last summand is projective.
By \eqref{eq:D.1} each of the three summands has only scalar endomorphisms.
The head and socle of an indecomposable projective group module are isomorphic.
If the module is not simple, the map through its head into its socle gives a nonzero noninvertible endomorphism.
Thus the last summand is a simple module of defect zero and degree $m=n(n-3)/2$.
Testing whether $9+8m$ is a square leaves only row~7 in characteristic five, giving $n=250$.
This contradicts $n\equiv3\pmod5$.

Both ideals are therefore zero.
Neither $E$ nor $D$ has a composition factor of defect zero, since such a factor always splits off.
Write $\phi=a+ib$ with $a,b$ real-valued.
Take inner products of
\[
 \phi\bar\phi-\operatorname{Re}(\phi^2)=2b^2
 \tag{D.2}\label{eq:D.2}
\]
with all characters of defect zero.
Each resulting inner product on the right must vanish.
Using one variable $y_g=b(g)^2$ for each inverse pair of classes, we obtain the coefficient
$(\chi(g)+\chi(g^{-1}))/|C_N(g)|$ after dividing by two.
In characteristic five the only possible nonreal pairs for the principal block are represented by $24c,31a,39a$, and the matrix has zero kernel.
In characteristic seven, in the order $12a,24a,24c,27b,31a,36b$, the kernel is spanned by $(0,0,24,27,31,36)$.
The imaginary parts of the ordinary characters at $24c$ and $36b$ are rational multiples of $\sqrt{24}$ and $\sqrt{12}$, respectively.
A nonzero solution would make the ratio of two rational squares equal to $1/3$, which is not a rational square.

\paragraph{The fourth Janko group in characteristic three.}
Only block~2 remains.
Restrict to the subgroup \texttt{mx1j4} as in Section~\ref{sec:D.3}.
All sixteen fusions give the same multiplicity matrix up to the allowed column permutations, and the rank is nine both before and after restriction.
After dropping the pivots of degree greater than $109576$, the nine possibly nonzero coordinates are as follows.

\begin{center}
\setlength{\tabcolsep}{1.21em}
\begin{tabular}{cccccc}
\toprule
Degree & $45$ & $990$ & $1288$ & $34155$ & $69552$ \\
\midrule
Multiplicities & $c-d,d$ & $-b,b$ & $c$ & $-b,b$ & $-a,a$ \\
\bottomrule
\end{tabular}
\end{center}

Nonnegativity forces $a=b=0$.
The two remaining coefficients $c-d,d$ multiply precisely the restrictions of ordinary rows~2 and~3.
Since restriction is injective, the same holds for the original character.
Simplicity allows only one of these rows, with coefficient one.
Rows~2 and~3 are dual to each other in block~2.
Their exterior squares are rows~7 and~6, in blocks~4 and~3 respectively.
Hence after reduction $\Lambda^2 V$ cannot have $V^\vee$ as a quotient.

\paragraph{The fourth Janko group in characteristic eleven.}
Only the principal block remains.
The subgroups $2^{10}{:}L_5(2)$ and \texttt{J4M4} have order prime to eleven.
Their six and sixteen possible fusions, respectively, give one matrix per subgroup up to permutations of equal-degree columns.
Restriction lowers the rank from forty to thirty-six, but the antisymmetric part still has rank six.
Thus a nonreal character remains nonreal on restriction to the two subgroups taken together.

For each subgroup $H$, let $b$ be the largest multiplicity in the ordinary coset character.
Taking $H$-fixed points is exact, and every simple module occurs in the reduction of an ordinary irreducible character.
Its fixed space therefore has dimension at most $b$.
By \eqref{eq:14},
\[
 \sum_Y [V|_H:Y]^2=\dim E^H\le 2+2b.
\]
The two values of $b$ are two and six.
Use the elimination of Section~\ref{sec:D.3} with the bounds six and fourteen on the sums of squares in place of the degree bound.
Only six nonreal vectors remain.
On $H=2^{10}{:}L_5(2)$ each is the restriction of ordinary row~2 or~3 with at most two trivial summands added.

For any of the six fusions, either row restricts to a sum $X\oplus Y$ of simple modules of dimensions $465$ and $868$ respectively.
The character table gives $X\not\cong X^\vee$ and $[\Lambda^2(X\oplus Y):X^\vee]=0$.
Adding trivial summands contributes only copies of $X$, $Y$ and the trivial module to the exterior square.
Thus $X^\vee$ occurs in $V^\vee|_H$ but not in $(\Lambda^2 V)|_H$, so multiplication cannot map $\Lambda^2 V$ onto $V^\vee$.

\subsection{The triple Fischer cover}\label{sec:D.6}

Take $H=3\times\mathrm{Fi}_{23}$.
There are $v=306936$ cosets and the coset action has rank three, as seen from the
\href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/Fi23.html}{subgroup data}.
If $n>783$, then $n^2-2>2v$, so the coset bound gives
\[
 \dim\operatorname{End}_H V\le2.
 \tag{D.3}\label{eq:D.3}
\]
Indeed, restrict an equivariant map from the coset module to $E$ to the augmentation submodule and reduce modulo scalars.
Its image can lie only in the smaller of the two simple modules.
Rank three then allows at most one independent map modulo the constant scalar maps.

With the central character fixed, apply the rational elimination of Section~\ref{sec:D.3} to the restriction to $H$, first setting to zero the coordinates of degree above the bound in Section~\ref{sec:D.4}.
All four possible fusions give the same multiplicity matrix.
For block~47 in characteristic five, restriction is injective on the space spanned by the rows of the block on $p$-regular classes.
The surviving space is the line spanned by the restriction of ordinary row~113, with one coordinate equal to one.
Thus the only possible simple character is the reduction of that row, contrary to Section~\ref{sec:D.4}.

For block~45 in characteristic five and block~55 in characteristic seven we obtain nonnegative integer parameters $x,y,z$ with $z\ge x$.
The table gives the multiplicities by degree.

\begin{center}
\small
\setlength{\tabcolsep}{1.13em}
\begin{tabular}{*{9}{c}}
\toprule
Degree & $1$ & $782$ & $3588$ & $25806$ & $30888$ & $60996$ & $274482$ & $279565$\\
\midrule
$p=5$ & $z-x$ & $z$ & $y$ & $x$ & \textemdash & $y$ & \textemdash & $x$\\
$p=7$ & $z-x$ & $z$ & $y$ & $x$ & $w$ & $y$ & $w$ & $x$\\
\bottomrule
\end{tabular}
\end{center}

In characteristic seven there is an additional nonnegative integer parameter $w$.
If $x>0$, the constituents of degrees $782,25806,279565$ belong to three distinct blocks.
The three block projections contradict \eqref{eq:D.3}, so $x=0$.

Each remaining parameter controls a pair of distinct simple modules.
If $C$ is the decomposition matrix of the subgroup, its Cartan matrix is $C^{\mathsf T}C$.
Take the entries for $1,782,3588,60996$ in characteristic five and all eight entries in characteristic seven.
The corresponding principal submatrix has zero off-diagonal entries.
Thus there are no first extensions between distinct types, and the restriction splits as a direct sum by type of composition factor.
If a summand has length greater than one, projecting onto a simple quotient and embedding it into the socle gives a nonzero noninvertible endomorphism.
Consequently \eqref{eq:D.3} allows just one pair with each member occurring once.
When $n\le783$, the degrees alone force the first pair.

Filtering the exterior square along a short exact sequence shows that its composition multiplicities are determined by the composition factors of the original module.
In degree $783$ the restriction agrees with ordinary row~109.
On restricting the exterior square minus the dual to $\mathrm{Fi}_{23}$ we find the trivial module with multiplicity $-1$, contrary to the surjection given by the product.

The restriction in degree $64584$ agrees with row~111.
In characteristic seven the restriction in degree $305370$ agrees with row~113 minus row~109.
The ranks of the full row space on $p$-regular classes and its restriction are $16,15$ in characteristic five and $22,21$ in characteristic seven.
Hence, modulo functions vanishing on $p$-regular classes, every lift is the indicated representative plus $u$ times a fixed kernel vector, with $u\in\mathbb Q$.

Choose a vector in the rational kernel of the restriction matrix that is nonzero on the $p$-regular classes.
Scale it so that the quadratic coefficient below has absolute value two.
For a character $\psi$ of defect zero and a lift $x$, the inner product $\langle x\bar x,\psi\rangle$ gives the composition multiplicity of $\psi^0$ in $E$, since $\psi$ vanishes on the $p$-singular classes.
It is either zero or one, since $U$ and $B$ are nonisomorphic and $\Gamma=N$.

Row~22 in characteristic five gives $2u^2$, and row~6 in characteristic seven gives $-2u^2$.
Both force the rational number $u$ to be zero.
Section~\ref{sec:D.4} therefore excludes both cases of degree $64584$ by the calculation for row~111.
For the remaining difference of characters, row~24 occurs twice in $E$, again a contradiction.

\subsection{The two tensor products for the Monster}\label{sec:D.7}

We now consider the Monster for $p=3,5,7,11,13$.
For the recomputation of its ordinary table see Breuer, Magaard and Wilson~\cite{BMW}.
The data below are calculated from the
\href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/M.html}{ordinary table and subgroup class fusions for the Monster}.

\paragraph{The block containing $V$.}
In characteristic three, Section~\ref{sec:D.4} has already placed $V$ in the principal block.
In each of the other four characteristics the principal block is the only block of full defect.
If $p\nmid n$, then $\phi$ must belong to a block of full defect.
Otherwise every ordinary degree in its block would be divisible by $p$, and the integral spanning property would give $p\mid n$.
Now suppose $p\mid n$.
By \eqref{eq:17}, $U$ and the trivial module are composition factors of the same indecomposable module $A$.
Thus $E$ has at most one constituent of defect zero.

The ordinary table gives the following list of nonprincipal blocks of positive defect that can contain a nonreal character.
We list one class from each inverse pair.
The two real-valued ordinary characters of defect zero in the last column both take the value one on all the listed classes and their inverses.

\begin{center}
\small
\setlength{\tabcolsep}{1.82em}
\begin{tabular}{cccc}
\toprule
$p$ & Block & Possible nonreal classes & Rows of defect zero \\
\midrule
7 & 2 & $31a,62a,93a$ & $65,137$ \\
11 & 2 & $39c,78b$ & $167,182$ \\
13 & 2 & $23a,46a,69a$ & $76,96$ \\
\bottomrule
\end{tabular}
\end{center}

If $\phi$ belongs to one of these blocks, take the inner product of both sides of \eqref{eq:D.2} with each of the two characters of defect zero.
The left side gives the difference of the corresponding composition multiplicities in $E$ and $V\otimes V$.
The right side is strictly positive because $b^2$ is nonnegative and not identically zero.
Thus $E$ would have at least two constituents of defect zero, a contradiction.

\paragraph{The action of the centralizer.}
Take $t\in 2a$ and $H=C_{\mathbb M}(t)=2.\mathbb B$.
Consider the following coset actions.
\begin{itemize}\setlength{\itemsep}{3pt}
\item The permutation character on $2a$ contains rows $1,2,4,5,9,14,21,34,35$ once each, so the action has rank nine.
The products of two elements of $2a$ lie in exactly nine classes,
$1a,2a,2b,3a,3c,4a,4b,5a,6a$, each closed under inversion.
Thus every orbit on ordered pairs is invariant under interchanging the two points.
\item The centralizer of an element of $3a$ and the normalizer of the subgroup it generates are $3.\mathrm{Fi}_{24}'$ and $3.\mathrm{Fi}_{24}'.2$, respectively.
Their coset characters both have inner product $22$ with the permutation character on $2a$.
Thus $H$ has the same number of orbits on $3a$ as on its inverse pairs.
Every $x\in3a$ is therefore conjugate to $x^{-1}$ under $H$.
\end{itemize}

Checking all possible fusions shows that for $2.\mathbb B$ the images can differ only by inversion at some positions.
For the other two subgroups the orbit counts are unchanged.

In $D_0$ take the images of the conjugate differences for $2a$ and of the elements $x-x^{-1}$ for $x\in3a$.
Their spans are nonzero and orthogonal, so they give the two simple modules, which we denote by $F_2,F_3$ in that order.
Every $Y\in E^H$ is orthogonal to every $x-x^{-1}$ under the trace pairing.
Hence the maps into $D_0$ obtained from conjugate differences of $Y$ have image in $F_2$.
The coset bound and the symmetry of the orbits on ordered pairs give $\dim E^H\le2$.
Since $I,t$ are linearly independent,
\[
 \operatorname{End}_H V=kI+kt.
\]
Thus the positive and negative eigenspaces of $t$ on $V|_H$ each belong to a single block.
If either involved two blocks, a block projection would give a third independent endomorphism.

Restrict $r=\phi+\bar\phi$ to $H$.
Duality replaces a block by its dual and preserves the sign of the central involution.
Hence each sign allows at most one block and its dual.
By the fusion check above, the restriction of $r$ is independent of the choice of fusion.

Write $r$ as an unknown rational linear combination of twice the real parts of the ordinary characters in the principal block of the Monster.
In $H$ choose in turn one block of each sign, grouping each with its dual.
The contribution of every other block must vanish on the $p$-regular classes.
To test this, multiply the restriction coefficients for that block by the Gram matrix of its ordinary characters on the $p$-regular classes, weighted by class sizes.
We also exclude blocks of defect zero whose degrees exceed the bound in Section~\ref{sec:D.4}.
Both signs must contribute since $t$ is nonscalar.

Denote the resulting rational space for $r$ by $F$.
We list one representative of each pair of dual blocks.

\begin{center}
\setlength{\tabcolsep}{1.76em}
\begin{tabular}{ccc}
\toprule
$p$ & Pair of blocks of $H$ & $\dim F$ \\
\midrule
3 & $1,16$ & 36 \\
5 & $1,53$ & 7 \\
$7,11$ & None & 0 \\
13 & $2,125$ & 1 \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Characteristics five and thirteen.}
A check of the ordinary table shows that each column is rational or has all its entries in a single imaginary quadratic field.
In a nonreal column choose a nonzero difference between an ordinary character value and its complex conjugate, and write its square as $-d$.
All such differences in the column are rational multiples of this one.
Writing $\phi=a+ib$ as before, we see that $a$ is rational-valued and $b(g)^2\in d\mathbb Q^2$.
The square is unchanged by inversion and can be nonzero only on the nonreal pairs allowed by the principal block.
Since $V$ is not self-dual, these squares cannot all vanish.

On the $p$-regular classes let column $i$ of $R$ be twice the real part of ordinary irreducible character $i$.
Let $I$ have as columns the indicator functions of the pairs just described, and write $b^2=Iy$.
If all composition factors of a module belong to a set $J$ of blocks, the real part of its character belongs to the column space of $R_J$, the submatrix of $R$ with columns from those blocks.

Let $F^2$ denote the span of the pairwise pointwise products of basis vectors of $F$, including their squares.
As $F_2$ is a subquotient of the permutation module on $2a$, its block $s$ contains one of the nine ordinary characters listed above.
If $F_3$ belongs to block $j$, then $\phi\bar\phi=a^2+b^2$ gives
\[
 Iy\in F^2+\operatorname{im} R_{\{1,s,j\}}.
\]
Solving for each $s,j$ gives only the zero solution in characteristic thirteen.
In characteristic five the solution space has dimension at most two, and
\[
 78y_{104a}=104y_{78b},\qquad
 y_{78b}\in39\mathbb Q^2,\quad y_{104a}\in104\mathbb Q^2.
\]
If these coordinates were nonzero, two rational squares would have ratio two.
Setting $y_{78b}=0$ leaves solutions supported only on the inverse pair represented by $93a$.

The indicator of this pair requires at least ten blocks.
Omitting any one of blocks $1,4,5,6,21,22,23,26,27,35$ leaves columns that do not span this indicator.
On the left of \eqref{eq:D.2} each term uses at most three blocks, since the two endomorphism spaces in \eqref{eq:D.1} have dimension three and the projections onto distinct blocks are linearly independent.
The left side therefore belongs to the column space of $R$ for at most six blocks, contradicting the lower bound.

\subsection{Characteristic three and six ordinary characters}\label{sec:D.8}

In characteristic three the space $F$ of Section~\ref{sec:D.7} has dimension thirty-six.
A linear condition on $g\mapsto r(g^2)$ reduces this to twenty.
We then use the fixed space of a $2$-group to put $r$ in the span of six ordinary characters and determine the parity of the six coefficients.

\paragraph{Both tensor products belong to the principal block.}
In the relative trace ideal of Section~\ref{sec:D.5} take all subgroups with $|K|_3\le3^3$, where $|K|_3$ is the $3$-part of $|K|$.
If $Y\in\mathcal J(Z)$ and some $3$-group of order greater than $3^3$ fixes both $u\in Z$ and $f\in Z^\vee$, then $f(Yu)=0$.
Indeed, group the terms in each relative trace according to the orbits of this $3$-group on the cosets.
The terms in each orbit give equal contributions and every orbit length is divisible by three.

If $\mathcal J(E)\ne0$, the endomorphism algebra in Section~\ref{sec:D.5} shows that the ideal contains $J$ or the projection onto a nontrivial simple direct summand.
We consider the three possibilities.

Take $t,u\in2a$ and put $z=tu$.
Write $c_{i,j}^z$ for the number of ordered factorizations of $z$ as a product of elements in classes $i,j$.
By the nine orbits in Section~\ref{sec:D.7}, $C_{\mathbb M}(z)$ is transitive on the factorizations with $i=j=2a$.
The common centralizer of $t,u$ thus has order $|C_{\mathbb M}(z)|/c_{2a,2a}^z$.
All nine orders have $3$-adic valuation at least six.

\begin{enumerate}\setlength{\itemsep}{4pt}
\item If $J$ lies in the ideal, take the vector $z$ and the functional $X\mapsto\operatorname{tr}(zX)$.
We get $0=\operatorname{tr}(zJ(z))=\operatorname{tr}(tu)^2$.
This makes $F_2$ totally isotropic, a contradiction.
\item Suppose the ideal contains the projection $P$ onto the simple summand corresponding to $F_2$.
Then $t-P(t)$ is scalar.
Indeed, its conjugate differences vanish modulo scalars, so this follows from perfectness and Schur's lemma.
The common centralizer gives $\operatorname{tr}(uP(t))=0$.
Taking differences in $t$ and $u$ separately again makes $F_2$ totally isotropic.
\item Suppose the ideal contains the projection onto the simple summand corresponding to $F_3$.
For $x\in3a$, the element $x-x^{-1}$ itself lies in this summand, since any scalar component changes sign under conjugation taking $x$ to its inverse.
Take a $3$-group $Q$ of order greater than $3^3$ and let $R$ be the linear span of the matrices of $C_{\mathbb M}(Q)$.
For $x\in3a\cap C_{\mathbb M}(Q)$ we have $\operatorname{tr}((x-x^{-1})Z)=0$ for all $Z\in R$.
The radical of the trace pairing on $R$ is a two-sided ideal.
Modulo this ideal, $x=x^{-1}$ and $x^3=1$, so $x=1$.
Thus if $Q$ centralizes two elements $x,y$ of $3a$, every power of $xy$ has trace $n$.
\end{enumerate}

Fix $g$ and let $C_{\mathbb M}(g)$ act on the factorizations $xy=g$ with $x,y\in3a$.
If there is a factorization, some orbit length has $p$-adic valuation at most that of the total number of factorizations.
Hence for at least one pair the $p$-adic valuation of the order of its common centralizer is at least
\[
 v_p(|C_{\mathbb M}(g)|)-v_p(c_{3a,3a}^{\,g}).
\]
The class multiplication coefficients give the following bounds for six classes.

\begin{center}
\setlength{\tabcolsep}{1.12em}
\begin{tabular}{*{7}{W{c}{1.3em}}}
\toprule
$p$ & $2a$ & $3a$ & $3c$ & $4a$ & $4b$ & $5a$ \\
\midrule
3 & 6 & 13 & 7 & 6 & 4 & 5 \\
\bottomrule
\end{tabular}
\end{center}

Every entry exceeds three, and the square of an element of $4a$ belongs to $2b$.
These classes and their powers cover all nonidentity $3$-regular parts of products of two elements of $2a$.
In particular, the $3$-regular part of an element of $6a$ belongs to $2a$.
Thus $\operatorname{tr}(tu)=n$ for all $t,u\in2a$.
Taking conjugate differences again makes $F_2$ totally isotropic.

By \eqref{eq:D.1}, $\mathcal J(E)=\mathcal J(D)=0$.
If $|C_{\mathbb M}(g)|_p\le3^3$, take $K=C_{\mathbb M}(g)$ and let $F$ be the action of $g$ in the relative trace.
The class sum of $g$ therefore acts as zero on both modules.
But each nonprincipal block admits such a class sum acting nontrivially on its simple modules.
The columns below correspond to blocks~2 through~8 in order.

\begin{center}
\small
\setlength{\tabcolsep}{1.1em}
\begin{tabular}{c*{7}{W{c}{1.3em}}}
\toprule
Class & $4d$ & $4d$ & $7a$ & $7a$ & $4d$ & $5b$ & $5b$\\
\midrule
Central scalar mod $3$ & $2$ & $2$ & $1$ & $1$ & $1$ & $2$ & $2$\\
\bottomrule
\end{tabular}
\end{center}

The central characters agree within a block after reduction.
For each block in the table, choose an ordinary character $\chi$ and reduce $|g^{\mathbb M}|\chi(g)/\chi(1)$.
The results are all nonzero, so every composition factor of both tensor products belongs to the principal block.

\paragraph{From thirty-six dimensions to twenty.}
On $3$-regular classes, $\phi(g^2)$ is the difference of the characters of the symmetric and exterior squares.
Both belong to the principal block, so
\[
 r\in F,\qquad (g\mapsto r(g^2))\in\operatorname{im}_{\mathbb Q} R_{\{1\}}.
\]
These two linear conditions define a space $F_0$ of dimension twenty.
The first six rows $\chi_1,\ldots,\chi_6$ of the ordinary table are real-valued.
Their restrictions to the $3$-regular classes are linearly independent and belong to $F_0$.
We eliminate the other fourteen dimensions by nonnegativity of multiplicities.

\paragraph{From twenty dimensions to six.}
Take \href{https://www.math.rwth-aachen.de/homes/Thomas.Breuer/ctbllib/ctbltoc/data/M.html}{the fifth subgroup on the list of maximal subgroups},
$H_0=2^{10+16}.O_{10}^+(2)$, and put $K=O_2(H_0)$ and $Q=H_0/K$.
Restrict $V\oplus V^\vee$ to $H_0$ and take $K$-fixed points to get a $Q$-module.
This operation is exact since $|K|=2^{26}$.
At a $3$-regular element $hK$ of $Q$ the resulting character has value
\[
 \frac1{|K|}\sum_{x\in K}r(hx).
\]
Indeed, $K\langle h\rangle$ has order prime to three, so we can use the averaging projection in characteristic zero.
Sum according to the sizes of the intersections of the coset with the conjugacy classes, then multiply by the inverse of the $3$-modular table of $Q$.
This gives the multiplicity of each composition factor.
Write $m_i$ for the $i$th multiplicity functional.
Since $r$ is rational-valued and $m_i(r)$ is an integer, taking the Galois average of the coefficients of each functional leaves $m_i(r)$ unchanged.

The fifteen rows we use from the table of $Q$ are
\[
 7,\ 11,\ 12,\ 13,\ 15,\ 16,\ 19,\ 21,\ 25,\ 27,\ 29,\ 30,\ 32,\ 35,\ 39.
\]
All fifteen multiplicity functionals vanish on $\chi_1^0,\ldots,\chi_6^0$.
Write the functionals as rows on a basis of $F_0$.
The resulting matrix has rank fourteen and the kernel of its transpose is spanned by a vector whose entries are all strictly positive.
All four possible class fusions from $H_0$ to the Monster give these results.
Thus a positive linear combination of the fifteen nonnegative multiplicities is zero, so all fifteen vanish.
Their common kernel has dimension six, and consequently
\[
 r=\sum_{i=1}^6 c_i\chi_i^0.
\]

\paragraph{The parity of the six coefficients.}
Rows $1,2,4,6,8,9$ of the table of $Q$ correspond to self-dual modules.
Their multiplicity matrix on the six ordinary characters above is
\[
 \begin{pmatrix}
 1&1&0&2&4&0\\
 0&1&0&2&4&1\\
 0&0&1&1&1&1\\
 0&0&0&1&3&0\\
 0&0&0&0&1&0\\
 0&0&0&0&0&1
 \end{pmatrix}.
\]
Taking $K$-fixed points commutes with duality.
Hence $V$ and $V^\vee$ give the same multiplicity for each self-dual module.
Multiplying the matrix by the column $(c_i)$ therefore gives six even integers.
The matrix is upper triangular with every diagonal entry one, so reading from the last row upwards gives $c_i\in2\mathbb Z$ for every $i$.
This would make every composition multiplicity of $r$ even.
Yet $r=\phi+\bar\phi$ has two distinct simple constituents, each occurring once.

This excludes all cases in the table of Section~\ref{sec:D.2}.\hfill$\square$

\end{document}